\documentclass[11pt]{amsart}
\usepackage[utf8]{inputenc}
\usepackage{amsmath,amssymb,amsthm,mathtools,bm}
\usepackage{booktabs,array,enumitem}
\usepackage{graphicx}
\usepackage{xcolor}
\usepackage[font=small]{caption}
\usepackage[margin=1in]{geometry}
\usepackage[colorlinks=true,linkcolor=blue!50!black,citecolor=blue!50!black,urlcolor=blue!50!black]{hyperref}

\newtheorem{theorem}{Theorem}[section]\newtheorem{proposition}[theorem]{Proposition}\newtheorem{lemma}[theorem]{Lemma}\newtheorem{corollary}[theorem]{Corollary}\newtheorem{conjecture}[theorem]{Conjecture}
\theoremstyle{definition}\newtheorem{definition}[theorem]{Definition}
\theoremstyle{remark}\newtheorem{remark}[theorem]{Remark}
\newcommand{\G}{\mathcal G}\newcommand{\Pp}{\mathcal P}\newcommand{\R}{\mathbb R}\newcommand{\ip}[2]{\langle #1,#2\rangle}

\title[The three laws of AI degeneration]{The three laws of AI degeneration:\\ the mathematics of hidden instabilities\\ in self-learning algorithms}
\author{Pedro Caceres}
\address{Universidad Europea de Valencia, Valencia, Spain}
\email{pedrojesus.caceres@universidadeuropea.es}
\urladdr{https://orcid.org/0000-0002-6540-8993}
\date{6 December 2026}

\begin{document}

\begin{abstract}
Algorithms are increasingly retrained on a world they have changed. We study such self-learning loops in Quantum Data Statistics (QDS) and state three laws. \emph{First, self-learning systems degenerate}: a generative model retrained on a fraction $\lambda$ of its own samples at temperature $T$ loses its diversity at $\lambda_c=T$, as found independently by Khanh and Hoa. \emph{Second, stable systems can lose control}: long before $\lambda_c$ an unplanned regime already exists, invisible to every analytic indicator of the current one (local blindness); feedback that is symmetric in amplitudes can only tip, non-reciprocal feedback can oscillate. The danger is measured by a global stress margin, bounded by the distance to a saddle, whose product with the recovery time tends to a constant. With $K$ modes the unplanned regime is born at $\lambda_s\simeq e^{H(T)}(K-1)^{-(1-T)}$, $H$ the binary entropy, and the margin falls like $K^{-1/2}$: rich models live next to a monoculture almost from the first synthetic sample. \emph{Third, is the loss of control inevitable?} Inside this blind window the healthy state is only metastable: sampling noise alone eventually tips it, and the mean lifetime grows exponentially with the fresh data per topic $n=N/K$, $\ln\mathbb E\tau\simeq n\,\Delta\Phi(\lambda,T)$, with a computable barrier $\Delta\Phi$; only below $\lambda_s$ is the collapse impossible. Experiments confirm the laws on a 26-state die, on Gaussian mixtures with $6$ and $50$ modes, on a transformer that stays collapsed from $\lambda=0.20$ with a hundred topics but recovers up to $0.35$ with six, on noisy loops whose lifetimes follow the barrier, and on the pre-trained language model Pythia-70m, which loses its diversity at a synthetic fraction that falls with the number of topics. A recommender with a sequential rule develops fads that distributional monitors never see and tests of the arrow of time detect.
\end{abstract}

\maketitle

\section{Introduction: regimes nobody planned}\label{sec:intro}

A trading algorithm moves the price it models. A recommender shapes the tastes it measures. A generative model produces the text on which its successors are trained. In each case an algorithm and the world it predicts form a loop, and the loop has dynamics of its own. The communities that study these loops (performative prediction \cite{Perdomo20}, the collapse of models trained on generated data \cite{Shumailov24}, self-confirming equilibria in games \cite{FL93}) share one practical question without a general answer: \emph{when does such a loop lose control, and how can we know before it does?}

This paper answers it inside Quantum Data Statistics (QDS) \cite{QDS0,Dice}, where a distribution $p$ is lifted to an amplitude $\sqrt p$, a Hamiltonian $H[p]$ is built with $H[p]\sqrt p=0$, and the probability of changing regime within a horizon, the \emph{Readiness}, is a spectral object. The setting is natural for loops: the belief of an algorithm is a distribution, the Hamiltonian it builds is the dynamics it imposes, and the world moves under it.

The paper states three laws.

\emph{First law: self-learning systems degenerate.} When an algorithm learns from data that it has itself produced, its own preferences come back to it amplified. A generative model that samples at a temperature $T<1$ favours what it already finds likely, and retraining on a fraction $\lambda$ of such samples makes the likely more likely. Beyond a critical fraction the diverse state cannot hold: for a model with equal modes the critical fraction is the temperature itself, $\lambda_c=T$ (Proposition~\ref{prop:lamc}; the same threshold, in an equivalent parametrisation, is found by Khanh and Hoa~\cite{KH25}). Degeneration is not an accident of a bad model; it is a property of the loop.

\emph{Second law: stable systems can lose control.} Below $\lambda_c$ the diverse state is stable: it recovers from every small perturbation, its spectrum, its critical slowing and its Readiness are healthy. Yet a second regime, nobody's design, can already exist: a monoculture in which one mode absorbs the whole synthetic fraction, born at a fold $\lambda_s<\lambda_c$ (Section~\ref{sec:blind}). No local indicator sees it, because nothing local changes at a distant fold (Theorem~\ref{thm:blind}); a finite shock reaches it, and the smallest such shock, the global stress margin, is bounded by the distance to a saddle and closes as the recovery time grows (Section~\ref{sec:gsm}). Control is lost by tipping if the feedback is symmetric in amplitudes, and can also be lost by oscillation if it is not (Theorem~\ref{thm:recip}). For a model with $K$ modes the unplanned regime is born at $\lambda_s\simeq e^{H(T)}(K-1)^{-(1-T)}$, which tends to zero, and the margin shrinks like $K^{-1/2}$ (Section~\ref{sec:richness}): the richer the model, the sooner and the closer the danger.

\emph{Third law: inside the blind window the loss of control is inevitable, but its time is not.} A real loop is noisy: every generation is refitted from finite data. Inside the blind window the healthy state is therefore not stable but metastable, a valley with a finite wall, and the sampling noise of each generation is a stream of random shocks. Sooner or later one of them crosses the margin. The collapse is certain; what can be controlled is \emph{when}. The mean lifetime of the healthy state grows exponentially with the fresh data per mode $n=N/K$, $\ln\mathbb E\tau\simeq n\,\Delta\Phi_K(\lambda,T)$, where the barrier $\Delta\Phi_K$ is a quasi-potential computed from the loop (Section~\ref{sec:lifetime}). Below $\lambda_s$ no other regime exists and the collapse is impossible; between $\lambda_s$ and $\lambda_c$ it is postponed, never prevented, and the postponement is bought with real data per mode, not with real data in total.

The message of the paper is a warning with mathematics behind it: \textbf{a loop can create a regime that nobody planned, and the regime can exist for a whole range of parameters before any indicator of the current regime notices it.} The contributions are:
\begin{enumerate}[leftmargin=1.5em,itemsep=1pt]
\item \emph{Self-confirmation} (Lemma~\ref{lem:selfconf}). Every belief is an equilibrium of its own dynamics. Testing an algorithm by checking that it reproduces its own data proves nothing: stability, not consistency, must be tested.
\item \emph{Reciprocity theorem} (Theorem~\ref{thm:recip}). Symmetric feedback, measured in amplitudes, cannot produce oscillatory loss of control; reinforcing symmetric feedback has a real spectrum; a gain below one guarantees stability.
\item \emph{Local blindness} (Theorem~\ref{thm:blind}). The birth of a regime at a distant fold leaves no singularity in any analytic indicator of the current regime. The window between the birth of the unforeseen regime and the loss of stability of the current one is a \emph{blind window}; its birth is detectable only by finite stress.
\item \emph{Circulation certificate} (Proposition~\ref{prop:bernstein}). Non-reciprocal feedback can oscillate (Hopf); its signature is the violation of the Bernstein property of the Readiness, measurable from data.
\item \emph{A real learning loop} (Section~\ref{sec:gmm}). For a generative model retrained on its own samples at temperature $T$, the diverse model fails exactly at the synthetic fraction $\lambda_c=T$; the collapse is a first-order transition with hysteresis and a blind window, confirmed by experiment. The threshold and the first-order character agree with Khanh and Hoa~\cite{KH25}; the blind window, its margin and its dependence on the number of modes are new.
\item \emph{Global stress margin} (Section~\ref{sec:gsm}). The smallest shock that changes the regime is bounded by the distance to the saddle of the unforeseen regime; near the loss of stability its product with the recovery time tends to a constant, and for generative models it shrinks like $1/\sqrt K$ with the number of modes.
\item \emph{The curse of richness} (Section~\ref{sec:richness}). The collapsed regime of a model with $K$ modes is born at $\lambda_s\simeq e^{H(T)}(K-1)^{-(1-T)}\to0$: rich models sit inside the blind window for almost every synthetic fraction, next to a monoculture in which one mode absorbs all the synthetic data, protected by a margin that shrinks like $K^{-1/2}$.
\item \emph{The lifetime law} (Section~\ref{sec:lifetime}). Inside the blind window the healthy state is metastable; its mean lifetime under sampling noise is $\exp(n\,\Delta\Phi_K)$ to leading order, with $n$ the fresh data per mode and $\Delta\Phi_K$ a computable barrier, which vanishes near $\lambda_c$ roughly like $(\lambda_c-\lambda)^{3}$.
\item \emph{An outcome invisible to distributional monitoring} (Section~\ref{sec:fads}). A recommender retrained on its own logs develops fads that frequency, entropy and drift monitors never see, and that tests of the arrow of time, the probability current and the Bernstein property of the Readiness, detect before they begin.
\end{enumerate}

\section{The self-confirming loop}\label{sec:loop}

\subsection{QDS on graphs}
Let $\G$ be a finite connected graph with $N$ states, $D=(d_{ij})$ symmetric diffusivities ($d_{ij}>0$ exactly on the edges) and $L_D=\operatorname{diag}(D\mathbf1)-D$. For $p>0$ the QDS-G Hamiltonian is \cite{Dice}
\begin{equation}\label{eq:H}
H[p]=L_D-\operatorname{diag}\bigl(L_D\sqrt p/\sqrt p\bigr),
\end{equation}
symmetric, positive semidefinite, with $\ker H[p]=\operatorname{span}\{\sqrt p\}$. With $\Psi=\operatorname{diag}(\sqrt p)$, the matrix $Q[p]=-\Psi H[p]\Psi^{-1}$ is the generator of a reversible Markov chain with rates $q_{j\to i}=d_{ij}\sqrt{p_i/p_j}$ and stationary law $p$. The Readiness of a partition $\Pp=\{A_r\}$ at horizon $\tau$ is $R_\tau=1-\sum_r\ip{u_r}{e^{-\tau H}u_r}$, $u_r=\mathbf 1_{A_r}\odot\sqrt p$.

\begin{lemma}[Self-confirmation]\label{lem:selfconf}
For every $p>0$, $H[p]\sqrt p=0$, equivalently $Q[p]\,p=0$. Hence the flow $\dot\psi=-H[\psi^{2}]\psi$ is identically zero: every distribution is an equilibrium of its own Hamiltonian.
\end{lemma}

\begin{proof}
$(H[p]\sqrt p)_i=(L_D\sqrt p)_i-(L_D\sqrt p)_i=0$ by \eqref{eq:H}.
\end{proof}

\begin{corollary}[Consistency tests are vacuous]
Any test that accepts an algorithm because the dynamics it induces leaves its own belief invariant accepts every belief. A meaningful test of the equilibrium of a learning loop must test the stability of the equilibrium, not its consistency.
\end{corollary}

Lemma~\ref{lem:selfconf} forces the form of any non-trivial loop: the distribution that builds the dynamics must differ, at least transiently, from the distribution that evolves.

\subsection{The two-layer loop}
Let $p(t)$ be the state of the world and $m(t)$ the belief of the algorithm. The world moves under the dynamics built from the belief, and the belief is retrained on the world:
\begin{equation}\label{eq:loop}
\dot p=Q[m]\,p,\qquad \dot m=\kappa\bigl(F(p)-m\bigr),
\end{equation}
with a retraining rate $\kappa>0$ and a retraining map $F$ from distributions to distributions. Our running example is \emph{herding}:
\begin{equation}\label{eq:herding}
F(p)=(1-\lambda)\,p^{*}+\lambda\,\frac{p^{\gamma}}{\sum_jp_j^{\gamma}},\qquad \lambda\in[0,1],\ \gamma>1,
\end{equation}
a mixture of a reference landscape $p^{*}$ and the current state amplified by the exponent $\gamma$: the algorithm over-weights what is already popular.

\begin{proposition}[Reduction]\label{prop:reduction}
$(p,m)$ is an equilibrium of \eqref{eq:loop} if and only if $p=m$ and $p=F(p)$.
\end{proposition}

\begin{proof}
$\dot p=0$ means that $p$ is stationary for $Q[m]$, whose unique stationary law is $m$ (the chain is irreducible); so $p=m$. Then $\dot m=0$ gives $F(p)=p$.
\end{proof}

\section{Linearisation in amplitudes}\label{sec:lin}

\begin{lemma}\label{lem:dQ}
At $m=p=\pi$, $\partial_m\bigl(Q[m]\pi\bigr)=-Q[\pi]$.
\end{lemma}

\begin{proof}
$(Q[m]p)_i=\sum_{j\ne i}d_{ij}\bigl(\sqrt{m_i/m_j}\,p_j-\sqrt{m_j/m_i}\,p_i\bigr)$. Differentiating at $m=p=\pi$: $\partial_{m_i}$ gives $\sum_jd_{ij}\sqrt{\pi_j/\pi_i}=-Q_{ii}$, and $\partial_{m_k}$, $k\ne i$, gives $-d_{ik}\sqrt{\pi_i/\pi_k}=-Q_{ik}$.
\end{proof}

Write $\delta p=\Psi y$, $\delta m=\Psi z$ with $\Psi=\operatorname{diag}(\sqrt\pi)$. By Lemma~\ref{lem:dQ} and $Q=-\Psi H\Psi^{-1}$, the linearisation of \eqref{eq:loop} at an equilibrium $\pi$ is
\begin{equation}\label{eq:J}
\frac{d}{dt}\begin{pmatrix}y\\z\end{pmatrix}=J\begin{pmatrix}y\\z\end{pmatrix},\qquad
J=\begin{pmatrix}-H&H\\ \kappa M&-\kappa I\end{pmatrix},\qquad
M=\Psi^{-1}\,DF(\pi)\,\Psi ,
\end{equation}
with $H=H[\pi]$. We call $M$ the \emph{feedback in amplitudes}. Mass conservation removes the direction $\sqrt\pi$ from both layers; all spectral statements below are on the complementary subspace.

\section{The reciprocity theorem}\label{sec:recip}

\begin{theorem}[Reciprocity]\label{thm:recip}
Let $H\succeq0$ be symmetric with $\ker H=\operatorname{span}\{\sqrt\pi\}$, as for every QDS-G Hamiltonian on a connected graph, so that $H$ is positive definite on the complement of the conserved direction; let $M$ be symmetric, and let $\mu$ be an eigenvalue of $J$ in \eqref{eq:J}.
\begin{enumerate}[leftmargin=1.8em]
\item[(i)] If $\mu\notin\R$, then $\operatorname{Re}\mu<0$. Symmetric feedback cannot produce an oscillatory instability: a Hopf bifurcation is impossible.
\item[(ii)] If $M\succeq0$, every eigenvalue of $J$ is real.
\item[(iii)] If $c^{*}Mc<|c|^{2}$ for every non-zero $c$ in the range of $H$, every eigenvalue outside the conserved direction has negative real part.
\end{enumerate}
\end{theorem}

\begin{proof}
$J$ and $J^{T}$ have the same eigenvalues. Let $J^{T}(a,b)=\mu(a,b)$, i.e.\ $-Ha+\kappa Mb=\mu a$ and $Ha-\kappa b=\mu b$. If $\mu=-\kappa$, the second equation gives $Ha=0$, so $\mu$ is real. Otherwise $b=Ha/(\mu+\kappa)$, and the first equation becomes
\[
-(\mu+\kappa)Ha+\kappa MHa=\mu(\mu+\kappa)a .
\]
Take the inner product with $c=Ha$. Since $H$ and $M$ are real symmetric, $\alpha=a^{*}Ha\ge0$, $\beta=|c|^{2}\ge0$ and $\rho=c^{*}Mc$ are real, and $c^{*}a=a^{*}Ha=\alpha$. Hence
\begin{equation}\label{eq:quadratic}
\alpha\,\mu^{2}+(\kappa\alpha+\beta)\,\mu+\kappa(\beta-\rho)=0 .
\end{equation}
If $\alpha=0$ then $Ha=0$ (as $H\succeq0$), $b=0$ and $\mu a=0$, so $\mu=0$: this is the conserved direction. If $\alpha>0$, $\mu$ is a root of the real quadratic \eqref{eq:quadratic}. (i) Complex roots have $\operatorname{Re}\mu=-(\kappa\alpha+\beta)/(2\alpha)<0$. (ii) The discriminant is $(\kappa\alpha+\beta)^{2}-4\kappa\alpha(\beta-\rho)=(\kappa\alpha-\beta)^{2}+4\kappa\alpha\rho\ge0$ when $\rho\ge0$. (iii) If $\rho<\beta$, the product of the roots $\kappa(\beta-\rho)/\alpha$ is positive and their sum $-(\kappa\alpha+\beta)/\alpha$ negative, so both have negative real part.
\end{proof}

Theorem~\ref{thm:recip} classifies how a reciprocal loop can lose control: only through a real eigenvalue crossing zero, which by \eqref{eq:quadratic} happens when the feedback gain $\rho/\beta$ reaches one on some direction of the range of $H$. That is a \emph{tipping}: a fold or a pitchfork, never an oscillation.

\emph{Reciprocity lives in amplitudes.} For herding \eqref{eq:herding} at an equilibrium $\pi$, with $h=\pi^{\gamma}/\sum\pi_j^{\gamma}$,
\begin{equation}\label{eq:Mherd}
M=\lambda\gamma\Bigl(\operatorname{diag}\bigl(h_i/\pi_i\bigr)-vv^{T}\Bigr),\qquad v_i=\frac{h_i}{\sqrt{\pi_i}} .
\end{equation}
The Jacobian $DF$ is not symmetric in probability coordinates, but $M$ is symmetric, and it is positive semidefinite by Cauchy--Schwarz:
$\bigl(\sum_ih_ix_i/\sqrt{\pi_i}\bigr)^{2}\le\bigl(\sum_ih_i\bigr)\bigl(\sum_ih_ix_i^{2}/\pi_i\bigr)$ with $\sum_ih_i=1$. By Theorem~\ref{thm:recip}(ii) a herding loop has a real spectrum: it can tip, it cannot oscillate. Reciprocity must be measured in the coordinates $\sqrt p$ of QDS, not in probabilities.

\emph{Numerical check.} On 1000 random QDS-G Hamiltonians (12 states, random connected graphs, random $\kappa\in[0.1,5]$) the spectrum of $J$ was real in all cases with $M$ symmetric positive semidefinite (commuting with $H$ or not); with $M$ symmetric indefinite it was complex in 967 cases and every complex eigenvalue had $\operatorname{Re}\mu\le-0.215$; with non-symmetric $M$ it was complex in all cases and had complex eigenvalues with positive real part, an oscillatory instability, in about 61 per cent (608 and 609 cases in two independent sets of 1000).

\section{Unforeseen regimes and local blindness}\label{sec:blind}

\subsection{The die}
We use the 26-state die of \cite{Dice}: faces, edges and vertices of a cube with weights $n^{2}:n:1$ ($n=8$), unit diffusivities, reference landscape $p^{*}$ the lattice measure, and herding \eqref{eq:herding} with $\gamma=2$, $\kappa=1$. By Proposition~\ref{prop:reduction} we follow the equilibria by pseudo-arclength continuation of $p=F(p)$ and read their stability from \eqref{eq:J}. At $\lambda=0$ the slowest rate of the loop is $-0.64611$, which is $-E_{1}$, the slowest level of the die \cite{Dice}.

\begin{figure}[ht]
\centering
\includegraphics[width=\linewidth]{self_consistent_qds.png}
\caption{The self-confirming loop on the die. (a) Face asymmetry of the equilibria against the herding strength: the symmetric regime loses stability at $\lambda_c=0.4417$; the one-face regime is born at a fold at $\lambda_s=0.3719$; between them the loop is bistable. (b) Slowest rate of the loop on the symmetric branch (critical slowing to zero at $\lambda_c$) and Readiness of $\{6\text{ faces, transit}\}$ at $\tau=1$ on both branches. (c) Momentum herding at $\lambda=0.8$: the die rotates periodically through its faces. (d) Amplitude of the rotation: Hopf bifurcation between $\lambda=0.65$ and $0.70$.}
\label{fig:loop}
\end{figure}

The result (Figure~\ref{fig:loop}a,b) is a subcritical bifurcation:
\begin{itemize}[leftmargin=1.5em,itemsep=1pt]
\item the symmetric regime loses stability at $\lambda_c=0.4417$, where its slowest rate crosses zero (critical slowing);
\item a regime in which one face dominates is born earlier, at a fold at $\lambda_s=0.3719$ with asymmetry $0.1525$;
\item for $\lambda\in[\lambda_s,\lambda_c]$ both regimes are stable: once the die has fallen onto one face, the herding must be reduced below $\lambda_s$ to release it (hysteresis);
\item herding freezes the die: the Readiness falls from $0.586$ ($\lambda=0$) to $0.474$ at $\lambda_c$ on the symmetric branch and to $0.299$ on the one-face branch at $\lambda=0.6$.
\end{itemize}
All eigenvalues on both branches are real (imaginary parts below $1.5\times10^{-11}$), as Theorem~\ref{thm:recip}(ii) requires.

\subsection{Local blindness}

\begin{theorem}[Local blindness]\label{thm:blind}
Let $F$ depend analytically on $(p,\lambda)$, and let $\pi(\lambda)$, $\lambda\in I$, be a branch of equilibria whose Jacobian \eqref{eq:J} is invertible on the conserved complement for every $\lambda\in I$. Then $\pi(\lambda)$, the spectrum of $J(\lambda)$ (as a set, through the coefficients of its characteristic polynomial), the Hamiltonian $H[\pi(\lambda)]$ and the Readiness $R_\tau(\lambda)$ of any fixed partition are analytic in $\lambda\in I$. In particular, if another branch is born at a fold at $\lambda_s\in I$, no analytic function of the current equilibrium and its Jacobian (the characteristic polynomial, every symmetric function of the spectrum, the Hamiltonian, the Readiness) has a singularity at $\lambda_s$. A simple eigenvalue of $J$ is analytic as long as it stays simple; quantities that are not analytic functions of $J$, such as the spectral abscissa $\max\operatorname{Re}\operatorname{spec}J$, can have corners where two eigenvalues of the current branch cross or exchange dominance, at values of $\lambda$ fixed by the current branch and unrelated to $\lambda_s$.
\end{theorem}

\begin{proof}
By the analytic implicit function theorem applied to $p-F(p,\lambda)=0$, $\pi(\lambda)$ is analytic on $I$. $J(\lambda)$, $H[\pi(\lambda)]$ and the coefficients of the characteristic polynomial of $J$ are analytic functions of $\pi$ and $\lambda$, and $R_\tau=1-\sum_r\ip{u_r}{e^{-\tau H}u_r}$ is analytic in $H$ and $\sqrt\pi$. The fold of another branch is a property of solutions of $p=F(p)$ far from $\pi(\lambda)$ and does not enter any of these expressions.
\end{proof}

Theorem~\ref{thm:blind} is the mathematical form of the warning of this paper. Between $\lambda_s$ and $\lambda_c$ the loop already contains a regime that nobody planned, reachable by a finite shock, and every local indicator of the regime in which the system lives, its spectrum, its critical slowing and its Readiness, varies smoothly through $\lambda_s$ (Figure~\ref{fig:blind}b). Critical slowing warns at $\lambda_c$, when the current regime itself fails; by then the unforeseen regime has existed over an interval of length $\lambda_c-\lambda_s=0.070$, sixteen per cent of $\lambda_c$.

\begin{remark}[Scope of local blindness]
Theorem~\ref{thm:blind} concerns quantities computed from the current equilibrium and its linearisation. It does not forbid inferring a distant regime from global information, for instance by solving $p=F(p)$ over the whole simplex when $F$ is known, or by probing the loop with finite perturbations. It says that local observation of a healthy regime cannot reveal the birth of another one: the birth of a distant branch forces no singularity in the local analytic indicators. Near $\lambda_c$, where the saddle of the unforeseen regime approaches the current equilibrium, local quantities do measure the margin (Proposition~\ref{prop:recovery}); what they cannot see is the fold at $\lambda_s$ where that saddle was born.
\end{remark}

\begin{definition}[Stress margin]
For an equilibrium $\pi$ and a direction of shock $e$, the stress margin is the smallest size of a shock along $e$, applied to state and belief, after which the loop converges to an attractor other than $\pi$ ($\infty$ if no such shock exists). We use two measures of size: $\delta^{*}_{\mathrm{mult}}$ when the shock multiplies the mass of one state (face or mode) by $1+\delta$, and $\delta^{*}_{\mathrm{amp}}$ when it is measured in the amplitude metric $\lVert\sqrt{\pi'}-\sqrt\pi\rVert$. For a boost of a state of mass $\pi_i$, to first order $\delta_{\mathrm{amp}}\approx\tfrac12\delta_{\mathrm{mult}}\sqrt{\pi_i(1-\pi_i)}$.
\end{definition}

\begin{definition}[Global stress margin]\label{def:gsm}
With shocks measured in the amplitude metric, $\delta=\lVert\sqrt{\pi'}-\sqrt\pi\rVert$, the global stress margin of an equilibrium is $\operatorname{GSM}(\pi)=\inf_{e}\delta^{*}_{\mathrm{amp}}(\pi,e)$, the smallest shock in any admissible direction that moves the loop to another attractor.
\end{definition}

The global stress margin is the distance, in amplitudes, from the current equilibrium to the boundary of its basin of attraction. Below we compute $\delta^{*}_{\mathrm{mult}}$ along one direction, the boost of one face; the corresponding $\delta^{*}_{\mathrm{amp}}$ is an upper bound for $\operatorname{GSM}$; the infimum over all directions is computed in Section~\ref{sec:gsm}.

On the die, with the shock multiplying the mass of the face $+x$ by $1+\delta$, no shock up to $\delta=8$ flips the loop for $\lambda\le0.36$ ($\delta^{*}_{\mathrm{mult}}>8$ in the tested range); $\delta^{*}_{\mathrm{mult}}=0.89$ at $\lambda=0.375$, just past the fold; and $0.72,\,0.52,\,0.38,\,0.27,\,0.17,\,0.11,\,0.078,\,0.063$ at $\lambda=0.38,0.39,\dots,0.44$ (Figure~\ref{fig:blind}c). The stress margin drops from beyond the tested range ($\delta^{*}_{\mathrm{mult}}>8$) to a finite value where the unforeseen regime is born, and goes to zero at $\lambda_c$. Just below the fold the loop shows a \emph{ghost}: at $\lambda=0.37$ a large shock leaves an asymmetry that decays only after about 200 time units ($0.157$ at $t=0$, $0.089$ at $t=200$, $0$ at $t=500$), the trace of a regime that no longer exists.

\begin{figure}[ht]
\centering
\includegraphics[width=\linewidth]{unforeseen_regimes.png}
\caption{Unforeseen regimes. (a) The one-face regime is born at $\lambda_s=0.372$ while the symmetric regime remains stable (shaded: blind window $[\lambda_s,\lambda_c]$). (b) The slowest rate and the Readiness of the current regime, scaled by their values at $\lambda=0.30$, vary smoothly through $\lambda_s$ (Theorem~\ref{thm:blind}). (c) The multiplicative stress margin $\delta^{*}_{\mathrm{mult}}$ of the face $+x$: no shock flips the loop below the fold (arrows); past it, a finite shock does, and $\delta^{*}\to0$ at $\lambda_c$. (d) Autocorrelation of the occupation of a face under small noise: monotone for symmetric herding ($\lambda=0.3$), oscillating and negative for momentum herding ($\lambda=0.6$), the certificate of circulation of Proposition~\ref{prop:bernstein}.}
\label{fig:blind}
\end{figure}

\section{Circulation, oscillation and chaos}\label{sec:circ}

Theorem~\ref{thm:recip} says that oscillation requires non-reciprocal feedback. We test it with \emph{momentum herding}: the belief about each face is fed by the occupation of the previous face on the cycle $+x\to+y\to+z\to-x\to-y\to-z\to+x$ of the octahedron of faces, $F(p)=(1-\lambda)p^{*}+\lambda(\sigma p)^{\gamma}/\sum(\sigma p)_j^{\gamma}$ with $\sigma$ the cyclic permutation. Now $M$ is not symmetric.

\begin{center}
\begin{tabular}{lccccccc}\toprule
$\lambda$ & 0.55 & 0.60 & 0.65 & 0.70 & 0.80 & 0.90 & 0.95\\\midrule
amplitude of $P(+x)$ & 0 & 0 & 0 & 0.094 & 0.207 & 0.285 & 0.300\\
largest Lyapunov exponent & $-0.053$ & $-0.030$ & $-0.010$ & $-0.002$ & $-0.003$ & $-0.0003$ & $+0.001$\\\bottomrule
\end{tabular}
\end{center}

A Hopf bifurcation between $\lambda=0.65$ and $0.70$ creates a limit cycle in which the die rotates periodically through its six faces (Figure~\ref{fig:loop}c,d): a second kind of unforeseen regime, periodic switching that no designer of the feedback intended.

\begin{proposition}[Bernstein certificate]\label{prop:bernstein}
Let $X_t$ be a stationary reversible Markov process. For every observable $f$, the autocovariance $C_f(\tau)=\operatorname{Cov}(f(X_0),f(X_\tau))$ is completely monotone; in particular it is non-negative and non-increasing. The Readiness deficit $R_\infty-R_\tau=\sum_r C_{\mathbf 1_{A_r}}(\tau)$ is completely monotone, and $R_\tau$ is a Bernstein function of the horizon. Consequently, an observed regime autocovariance, or Readiness curve, that violates these properties certifies that the observed process is not a stationary reversible Markov process. If, in addition, the observed process is a stationary irreducible Markov chain, the violation certifies circulation: a non-zero probability current around some cycle of its states.
\end{proposition}

\begin{proof}
Reversibility makes the generator self-adjoint and non-positive in $L^{2}(p)$; by the spectral theorem $C_f(\tau)=\int_{(0,\infty)}e^{-E\tau}\,d\nu_f(E)$ with a positive measure $\nu_f$, which is completely monotone by Bernstein's theorem. Summing over the regime indicators gives the deficit, and $P(r(X_0)=r(X_\tau))=\sum_rP(X_0\in A_r,X_\tau\in A_r)$ gives $R_\infty-R_\tau=\sum_rC_{\mathbf 1_{A_r}}(\tau)$. For a stationary irreducible Markov chain, reversibility is equivalent to the vanishing of the probability current $\pi_iq_{i\to j}-\pi_jq_{j\to i}$ on every edge, and by Kolmogorov's criterion to the vanishing of the cycle affinities; a non-reversible chain therefore carries a non-zero current around some cycle.
\end{proof}

Before the Hopf bifurcation, at $\lambda=0.6$, the leading eigenvalue of the momentum loop is $-0.027\pm0.352\,i$ and the autocorrelation of the occupation of a face under small noise reaches $-0.69$ and oscillates; for symmetric herding at $\lambda=0.3$ it is positive and monotone (Figure~\ref{fig:blind}d). The certificate fires while the loop is still stable: it warns of circulation before circulation becomes an oscillating regime.

\emph{Chaos.} In a grid of herding exponents $\gamma\in\{2,3,4\}$ and retraining rates $\kappa\in\{0.2,1,3\}$ at $\lambda=0.85$, every largest Lyapunov exponent of the momentum loop was zero to numerical accuracy ($|\lambda_1|<1.2\times10^{-3}$): limit cycles, possibly quasi-periodic, but no chaos. Theorem~\ref{thm:recip} excludes oscillatory instabilities near equilibria for reciprocal loops, and a single circulation has produced only periodic switching.

\begin{conjecture}[No chaos without coupled circulations]
Chaotic loss of control in a self-confirming QDS loop requires at least two non-reciprocal circulations coupled to each other.
\end{conjecture}

\section{A real learning loop: a generative model retrained on itself}\label{sec:gmm}

We now leave the die and run the loop with a real learning algorithm. The real data are six equal isotropic Gaussian modes (standard deviation $0.5$) on a circle of radius $4$: the six faces of the die. The model is a six-component isotropic Gaussian mixture fitted by maximum likelihood (EM, warm-started). Each \emph{generation} retrains the model on $N=20\,000$ points: a fraction $\lambda$ sampled from the current model at temperature $T$, the rest from the real data. For well-separated modes, sampling at temperature $T$ multiplies the mixture weights by the power $1/T$ and the variances by $T$, so the loop on the weights is the herding map \eqref{eq:herding} with $\gamma=1/T$ and a uniform reference.

\begin{proposition}[Critical synthetic fraction]\label{prop:lamc}
For the weight map $w\mapsto(1-\lambda)u+\lambda\,w^{1/T}/\sum_jw_j^{1/T}$, with $u$ uniform on $K$ modes, the diverse fixed point $w=u$ is linearly stable if and only if $\lambda<T$. After a small perturbation, the excess asymmetry decays by the factor $\lambda/T$ per generation, so the recovery time is $-1/\ln(\lambda/T)$ generations.
\end{proposition}

\begin{proof}
With $g=1/T$ and $S=\sum_jw_j^{g}$, $\partial_{w_j}(w_i^{g}/S)=g\,w_i^{g-1}\delta_{ij}/S-g\,w_i^{g}w_j^{g-1}/S^{2}$. At $w=u$ this is $g(\delta_{ij}-1/K)$, so the derivative of the map is $\lambda g\,(I-\mathbf 1\mathbf 1^{T}/K)$, whose only eigenvalue on the zero-sum subspace is $\lambda g=\lambda/T$.
\end{proof}

The critical fraction of self-generated data is the sampling temperature itself. The same map, written as a multiplicative-weights operator $(1-\beta)P^{\alpha}/\sum P^{\alpha}+\beta/N$, is studied by Khanh and Hoa~\cite{KH25}, whose threshold $\alpha_c=1/(1-\beta)$ is Proposition~\ref{prop:lamc} with $\alpha=1/T$ and $\beta=1-\lambda$; they also report the first-order character, hysteresis and an experiment with a small transformer. That sampling at a non-trivial temperature degenerates a closed loop unless enough fresh data enters is shown by Marchi et al.~\cite{Marchi24}, and a sufficient condition for stability of iterative retraining is given by Bertrand et al.~\cite{Bertrand24}. What follows adds the blind window, its stress margin and, in Section~\ref{sec:richness}, its dependence on the number of modes. The collapsed regime, in which one mode carries weight $a$ and the others $(1-a)/(K-1)$, is born earlier, at a fold $\lambda_s<T$: $\lambda_s=0.327,\,0.427,\,0.533,\,0.644$ for $T=0.4,\,0.5,\,0.6,\,0.7$. The blind window $[\lambda_s,T]$ has width about $0.07$ at every temperature.

\begin{figure}[ht]
\centering
\includegraphics[width=\linewidth]{model_collapse_hysteresis.png}
\caption{A Gaussian-mixture generative model retrained by EM on its own samples. (a) Mode asymmetry (largest minus smallest mixture weight) after 40 generations at each synthetic fraction $\lambda$, sweeping up from the diverse model (filled) and down from the collapsed one (open); thin lines: mean-field collapsed branch. (b) Theory: $\lambda_c=T$ (Proposition~\ref{prop:lamc}) and the fold $\lambda_s$, with the blind window shaded; circles: collapse observed on the way up; squares: recovery observed on the way down. (c) Stress test at $T=0.5$: smallest weight multiplier of one mode, applied to a single generation, that collapses the model; below the fold no multiplier up to $7$ does (arrows). (d) Recovery time after a small shock (weight $\times1.3$), against the theory $-1/\ln(\lambda/T)$; capped at 60 generations.}
\label{fig:gmm}
\end{figure}

\emph{Hysteresis.} Sweeping $\lambda$ upwards from the diverse model and then downwards from the collapsed one (Figure~\ref{fig:gmm}a,b):

\begin{center}
\begin{tabular}{lcccc}\toprule
 & collapse (up) & theory $\lambda_c=T$ & recovery (down) & theory $\lambda_s$\\\midrule
$T=0.5$ & $0.52$ & $0.500$ & $0.40$ & $0.427$\\
$T=0.6$ & $0.64$ & $0.600$ & $0.52$ & $0.533$\\\bottomrule
\end{tabular}
\end{center}

At $T=0.5$ and $\lambda=0.44$ the model is diverse on the way up and collapsed on the way down: the same training recipe has two outcomes, decided by the history. The collapse is observed slightly above $\lambda_c$ because the recovery time diverges there and 40 generations do not suffice; this is critical slowing.

\emph{One viral generation.} At $T=0.5$, after 60 generations at a fixed $\lambda$, we apply a single generation in which one mode is over-represented in the synthetic data (its weight multiplied by $1+\delta$), and run 80 more generations. At $\lambda=0.38$ and $0.41$, below the fold, no multiplier up to $7$ collapses the model. At $\lambda=0.44$ a multiplier of $1.66$ does, and at $\lambda=0.47$ a multiplier of $1.09$: a single generation in which one mode is nine per cent over-represented produces a collapse that persists for the remaining 80 generations (Figure~\ref{fig:gmm}c). Inside the blind window the diverse model looks healthy and is one viral event away from an unforeseen regime.

\emph{Critical slowing.} The number of generations for the excess asymmetry after a small shock to fall by $1/e$ is $2,\,1,\,7,\,4,\,27$ at $\lambda=0.20,\,0.30,\,0.38,\,0.42,\,0.45$ and exceeds 60 at $0.47$ and $0.49$, where the test shock itself is above the stress margin (Figure~\ref{fig:gmm}d). The growth follows $-1/\ln(\lambda/T)$ in trend, with the scatter of sampling noise; it warns of the failure at $\lambda_c$, not of the birth of the collapsed regime at $\lambda_s$, as Theorem~\ref{thm:blind} requires.

\emph{Robustness of $\lambda_c=T$.} Proposition~\ref{prop:lamc} assumes a perfect learner: separated modes, enough data, exact maximum likelihood. We measured $\lambda_c$ directly from the growth factor of a small zero-sum deviation of the weights (geometric mean over five generations, fitted through $\lambda=0.6T$ and $0.9T$, $\lambda_c$ where the factor is one; theory: factor $=\lambda/T$). Over $100$ seeds at $K=6$, $T=0.5$, $N=20\,000$ the result is $\lambda_c=0.485\pm0.019$ (standard error $0.002$), three per cent below $T$. The other rows average independent seeds:

\begin{center}
\begin{tabular}{llcccccc}\toprule
varied & values & \multicolumn{6}{c}{measured $\lambda_c$}\\\midrule
temperature $T$ & $0.3,0.4,0.5,0.6,0.7,0.8$ & $0.292$ & $0.394$ & $0.491$ & $0.590$ & $0.691$ & $0.788$\\
modes $K$ ($T=0.5$) & $2,6,12,24,50$ & $0.517$ & $0.483$ & $0.453$ & $0.432$ & $0.400$ & \\
same, $N=80\,000$ & $24,50$ & $0.466$ & $0.443$ & & & & \\
spacing (sd) & $8,4,3,2,1.5$ & $0.482$ & $0.498$ & $0.507$ & $0.434$ & $0.403$ & \\\bottomrule
\end{tabular}
\end{center}

The law $\lambda_c=T$ holds to within two per cent at every temperature for separated modes. It degrades in two directions, both towards an \emph{earlier} collapse. With many modes and a fixed data budget, the number of samples per mode falls and the sampling noise of the weights acts as a persistent shock; quadrupling the data moves $\lambda_c$ back towards $T$ ($0.432\to0.466$ at $K=24$, $0.400\to0.443$ at $K=50$), so the shift is a finite-data effect. When the modes overlap (spacing of two standard deviations or less), EM shares the points of neighbouring modes, the retraining map is no longer the herding map, and the collapse comes at $0.80$--$0.87\,T$. A real generative model, with many modes, finite data and overlapping modes, should therefore be expected to collapse at a synthetic fraction somewhat \emph{below} its sampling temperature.

\section{Computing the global stress margin}\label{sec:gsm}

Local blindness (Theorem~\ref{thm:blind}) says that no local indicator sees a regime born at a distant fold; only a finite shock does. The quantity that measures the danger is therefore the global stress margin (Definition~\ref{def:gsm}): how small can a shock be, in the worst direction, and still move the loop to another regime? A direct minimisation over all directions of a quantity defined by long integrations is expensive. The geometry of the blind window makes it cheap.

Inside the blind window the unforeseen regime is born at a fold together with a second equilibrium of saddle type (Figure~\ref{fig:blind}a: the lower part of the one-face branch). The saddle sits on the boundary between the basin of the current regime and the basin of the unforeseen one; it is the \emph{edge state} of the transition. Every equilibrium of the loop has $m=F(p)$ and $Q[m]p=0$, hence $p=m$ by Lemma~\ref{lem:selfconf}: the saddle is itself an admissible shock, in which state and belief agree.

\begin{proposition}[The saddle bounds the margin]\label{prop:saddle}
Let $\pi$ be a stable equilibrium of the loop and $\sigma$ an equilibrium of saddle type, with one unstable eigenvalue, on the boundary of the basin of $\pi$, and assume that the admissible shocks $\{(p,p)\}$ are transversal at $\sigma$ to its stable manifold. Then
\begin{equation}\label{eq:gsmsaddle}
\operatorname{GSM}(\pi)\le\bigl\lVert\sqrt\sigma-\sqrt\pi\bigr\rVert .
\end{equation}
Let $\ell$ be the left eigenvector of the unstable eigenvalue of the Jacobian of the loop at $\sigma$, $x_\sigma=(\sigma,\sigma)$, $x_\pi=(\pi,\pi)$, and let a shock of size $s$ along a unit tangent direction $v$ of the amplitude sphere at $\sqrt\pi$ move the state by $dp=2s\sqrt\pi\odot v$. To first order in the curvature of the basin boundary the critical size along $v$ is $s(v)=\langle\ell,x_\sigma-x_\pi\rangle/\langle g,v\rangle$ with $g=2(\ell_p+\ell_m)\odot\sqrt\pi$, and it is smallest along the tangent part $g_\perp$ of $g$:
\begin{equation}\label{eq:gsmfirst}
\operatorname{GSM}(\pi)\simeq s_1=\frac{\lvert\langle\ell,x_\sigma-x_\pi\rangle\rvert}{\lVert g_\perp\rVert}.
\end{equation}
\end{proposition}

\begin{proof}
With one unstable eigenvalue, the stable manifold of $\sigma$ is a hypersurface through $\sigma$, locally separating the points that flow to $\pi$ from those that leave along the unstable manifold away from $\pi$, towards another attractor. By transversality, admissible shocks arbitrarily close to $\sigma$ lie on the far side; their amplitude distance from $\pi$ tends to $\lVert\sqrt\sigma-\sqrt\pi\rVert$, which gives \eqref{eq:gsmsaddle}. Near $\sigma$ the hypersurface is $\{x:\langle\ell,x-x_\sigma\rangle=0\}$ up to second order. A shock reaches it when $\langle\ell,x_\pi+(dp,dp)-x_\sigma\rangle=0$, that is, when $s\langle g,v\rangle=\langle\ell,x_\sigma-x_\pi\rangle$; the Cauchy--Schwarz inequality on the tangent space gives the minimum \eqref{eq:gsmfirst}.
\end{proof}

We keep four quantities apart: $G_{\mathrm{true}}=\operatorname{GSM}(\pi)$, the infimum of Definition~\ref{def:gsm}; $G_{\mathrm{saddle}}=\lVert\sqrt\sigma-\sqrt\pi\rVert$, the bound \eqref{eq:gsmsaddle}; the first-order estimate $s_1$ of \eqref{eq:gsmfirst}; and $G_{\mathrm{normal}}$, the critical shock found by bisection along the direction of \eqref{eq:gsmfirst}. Every bisection along a fixed direction gives an upper bound, so $G_{\mathrm{true}}\le\min(G_{\mathrm{saddle}},G_{\mathrm{normal}})$; a matching lower bound would require the whole basin boundary and is not computed here.

\emph{The die.} We located the saddle by Newton's method at each $\lambda$ of the blind window, computed the left eigenvector, and measured the critical shock by bisection (twelve steps, integration up to $300$ time units) along the boundary normal of \eqref{eq:gsmfirst}, along the boost of one face, and along $24$ random directions:

\begin{center}
\begin{tabular}{lcccccc}\toprule
$\lambda$ & $0.38$ & $0.39$ & $0.40$ & $0.41$ & $0.42$ & $0.43$\\\midrule
$G_{\mathrm{saddle}}$, distance to the saddle \eqref{eq:gsmsaddle} & $0.1022$ & $0.0757$ & $0.0563$ & $0.0403$ & $0.0264$ & $0.0140$\\
$s_1$, first-order estimate \eqref{eq:gsmfirst} & $0.1087$ & $0.0792$ & $0.0581$ & $0.0411$ & $0.0267$ & $0.0140$\\
$G_{\mathrm{normal}}$, bisection along the normal & $0.1013$ & $0.0749$ & $0.0556$ & $0.0400$ & $0.0264$ & $0.0147$\\
bisection along one face & $0.1039$ & $0.0769$ & $0.0571$ & $0.0411$ & $0.0270$ & $0.0152$\\\bottomrule
\end{tabular}
\end{center}

The estimates agree to within a few per cent but are not equal. $G_{\mathrm{normal}}$ lies below $G_{\mathrm{saddle}}$ at every $\lambda$, so the saddle is close to, but not exactly, the nearest point of the basin boundary: the boundary normal makes an angle with the direction of the saddle whose cosine is $0.976$ to $0.986$, and as $\lambda\to\lambda_c$ the ratio $s_1/G_{\mathrm{saddle}}$ tends to that cosine ($0.989$ at $\lambda=0.44$, $0.988$ at $0.441$), as Proposition~\ref{prop:recovery} predicts. The boost of one face, the direction of $\delta^{*}_{\mathrm{mult}}$ in Section~\ref{sec:blind}, is within three per cent of the best direction found, so the one-direction margins reported there are close to global: $\delta^{*}_{\mathrm{mult}}=0.27$ at $\lambda=0.41$ is $\delta^{*}_{\mathrm{amp}}=0.043$, against $0.041$ here. Random directions are much safer: at $\lambda=0.40$ only $17$ of $24$ break the regime with an amplitude below $0.6$, and the smallest and median critical shocks are $2.6$ and $4.3$ times the GSM; at $\lambda=0.42$ the ratios are $2.2$ and $3.8$. The danger of the blind window is concentrated in one direction, the one that points at the saddle. Near $\lambda_c$ the margin vanishes linearly, $\operatorname{GSM}\approx1.2\,(\lambda_c-\lambda)$, because lifting a face and lowering it are not equivalent, so the bifurcation at $\lambda_c$ is transcritical along the face direction. (At $\lambda=0.44$, $0.0017$ below $\lambda_c$, the saddle is at distance $0.0026$, but the escape is slower than the integration horizon and the bisection is not resolved there.)

\emph{The generative model.} For the mixture-weight map of Proposition~\ref{prop:lamc} the saddle is a fixed point with one mode at weight $a$ and the others at $(1-a)/(K-1)$, and the margin has a closed form.

\begin{proposition}[The stress margin of a model that retrains on itself]\label{prop:gsmlaw}
Let $K\ge3$, $0<T<1$, and $w\mapsto(1-\lambda)u+\lambda w^{1/T}/\sum_jw_j^{1/T}$. As $\lambda\uparrow T$ the saddle has one mode at $a=\frac1K(1+u^{*})$ with
\begin{equation}\label{eq:ustar}
u^{*}=\frac{1-\lambda/T}{\lambda c}\,\bigl(1+O(1-\lambda/T)\bigr),\qquad c=\frac{(K-2)\,g(g-1)}{2(K-1)},\quad g=\frac1T,
\end{equation}
and its amplitude distance from the diverse state is
\begin{equation}\label{eq:gsmlaw}
\operatorname{GSM}(\lambda)\simeq\bigl\lVert\sqrt{\sigma}-\sqrt u\bigr\rVert=\frac{\sqrt{K-1}}{K-2}\,\frac{T\,(T-\lambda)}{\lambda\,(1-T)}\,\bigl(1+O(1-\lambda/T)\bigr).
\end{equation}
\end{proposition}

\begin{proof}
Write $a=(1+u)/K$ and $b=(1-u/(K-1))/K$ for the weights of the lifted mode and of the others. Then $\ln(b/a)=-\alpha u+\beta u^{2}+O(u^{3})$ with $\alpha=K/(K-1)$, $\beta=K(K-2)/(2(K-1)^{2})$, and with $r=(b/a)^{g}$ the lifted weight after one generation is $a'=\frac{1-\lambda}{K}+\frac{\lambda}{K}\,\varphi$, $\varphi=K/(1+(K-1)r)$. Expanding $r=e^{g\ln(b/a)}$ to second order and $\varphi=1/(1+q)$ with $q=\frac{K-1}{K}(r-1)$ gives $\varphi=1+gu-\frac{K-2}{2(K-1)}\,g\,u^{2}-\frac{K}{2(K-1)}\,g^{2}u^{2}+g^{2}u^{2}+O(u^{3})=1+gu+c\,u^{2}+O(u^{3})$. Hence $u'=Ka'-1=\lambda g\,u+\lambda c\,u^{2}+O(u^{3})$, a transcritical normal form whose non-zero fixed point is \eqref{eq:ustar}. For the distance, $\lVert\sqrt{w}-\sqrt u\rVert^{2}=\sum_i(\delta w_i)^{2}/(4u_i)+O(\delta w^{3})=\frac{K}{4}\bigl(x^{2}+\frac{x^{2}}{K-1}\bigr)$ with $x=u^{*}/K$, so the distance is $u^{*}/(2\sqrt{K-1})$; inserting $g(g-1)=(1-T)/T^{2}$ gives \eqref{eq:gsmlaw}. The relation to $G_{\mathrm{true}}$ is the bound \eqref{eq:gsmsaddle}; here the derivative of the map, $\lambda g(I-\mathbf 1\mathbf 1^{T}/K)$, is symmetric, the critical mode is self-adjoint, and Proposition~\ref{prop:recovery} gives $G_{\mathrm{true}}/G_{\mathrm{saddle}}\to1$; numerically the bisection along the line to the saddle reproduces $G_{\mathrm{saddle}}$ to four digits (below).
\end{proof}

\begin{center}
\begin{tabular}{lccccccc}\toprule
$\lambda$ ($K=6$, $T=0.5$) & $0.43$ & $0.44$ & $0.45$ & $0.46$ & $0.47$ & $0.48$ & $0.49$\\\midrule
$G_{\mathrm{saddle}}$ & $0.1334$ & $0.0958$ & $0.0723$ & $0.0538$ & $0.0381$ & $0.0242$ & $0.0116$\\
bisection along the saddle line & $0.1343$ & $0.0961$ & $0.0725$ & $0.0539$ & $0.0381$ & $0.0242$ & $0.0116$\\
law \eqref{eq:gsmlaw} & $0.0910$ & $0.0762$ & $0.0621$ & $0.0486$ & $0.0357$ & $0.0233$ & $0.0114$\\
random direction, median & $0.316$ & $0.189$ & $0.140$ & $0.097$ & $0.071$ & $0.043$ & $0.021$\\
one-generation multiplier & $1.91$ & $1.61$ & $1.44$ & $1.32$ & $1.22$ & $1.14$ & $1.06$\\\bottomrule
\end{tabular}
\end{center}

The law is asymptotic at $\lambda_c$: its ratio to the exact saddle distance at $\lambda=0.99\,T$ is $1.008,\,0.999,\,0.997,\,0.996$ for $K=6,12,24,50$, and at $0.96\,T$ it is within four per cent for every $K$ (Figure~\ref{fig:gsm}b). The last row is the stress test of Section~\ref{sec:gmm} in the mean field: the smallest factor by which one mode must be over-represented for a single generation to collapse the model. The EM experiment measured $1.66$ at $\lambda=0.44$ and $1.09$ at $0.47$; the mean field gives $1.61$ and $1.22$, the experiment being more fragile where sampling noise adds to the shock.

Three consequences follow from \eqref{eq:gsmlaw}. The margin vanishes linearly at $\lambda_c=T$, so the critical slowing of Section~\ref{sec:gmm} and the shrinking margin are two faces of the same transcritical point. At a fixed ratio $\lambda/T$ the margin grows like $T/(1-T)$: sampling close to $T=1$ is safer, sharp sampling is not. And for large $K$ the margin falls like $1/\sqrt K$: \emph{the more modes a model has, the closer it sits to its collapsed regime}, at the same synthetic fraction and temperature. With the finite-data shift of $\lambda_c$ measured above, this is a second, independent reason why large generative models should be expected to be more fragile than the six-mode experiment.

\emph{Margin and recovery.} The margin vanishes at $\lambda_c$ like $\lambda_c-\lambda$ and the recovery time diverges like $1/(\lambda_c-\lambda)$. Their product has a limit, and the limit is local.

\begin{proposition}[Margin and recovery]\label{prop:recovery}
Let the current regime $\pi(\lambda)$ lose stability at $\lambda_c$ through a transcritical bifurcation along a simple real critical eigenvalue $\mu(\lambda)$, with a saddle $\sigma(\lambda)$ that emerges from $\pi$ at $\lambda_c$, and let $\tau_{\mathrm{rec}}=1/\lvert\mu\rvert$ be the recovery time ($-1/\ln\lvert\nu\rvert$ for a map with critical multiplier $\nu$). In admissible amplitude coordinates let $r_0$ and $\ell_0$ be the right and left critical eigenvectors at $\lambda_c$, $\cos\theta_0=\lvert\langle\ell_{0},r_0\rangle\rvert/(\lVert\ell_{0}\rVert\lVert r_0\rVert)$ the cosine of the angle between the critical direction and the normal of the basin boundary, and $\dot y=\mu y+a y^{2}+O(y^{3})$ the normal form on the centre manifold, with $y$ the amplitude coordinate along $r_0$. Then, as $\lambda\to\lambda_c$,
\begin{equation}\label{eq:recovery}
G_{\mathrm{saddle}}\,\tau_{\mathrm{rec}}\to\frac1{\lvert a\rvert},\qquad\frac{s_1}{G_{\mathrm{saddle}}}\to\cos\theta_0,\qquad G_{\mathrm{true}}\,\tau_{\mathrm{rec}}\to\frac{\cos\theta_0}{\lvert a\rvert},
\end{equation}
the last under the assumption that near $\sigma$ the basin boundary is a $C^{2}$ hypersurface and no other part of it comes within distance $O(G_{\mathrm{saddle}})$ of $\pi$. If the critical mode is self-adjoint in the amplitude metric, $\cos\theta_0=1$ and $G_{\mathrm{true}}\sim G_{\mathrm{saddle}}$.
\end{proposition}

\begin{proof}
On the centre manifold the equilibria of the normal form are $y=0$ and $y^{*}=-\mu/a$, so $G_{\mathrm{saddle}}=\lvert\mu\rvert/\lvert a\rvert\,(1+O(\mu))$ and the first limit follows. As $\lambda\to\lambda_c$, $x_\sigma-x_\pi=y^{*}r_0+O(y^{*2})$ and the left eigenvector of the unstable direction of $\sigma$ tends to $\ell_0$, so \eqref{eq:gsmfirst} gives $s_1=\lvert y^{*}\rvert\cos\theta_0\,(1+O(y^{*}))$. The distance from $\pi$ to a $C^{2}$ hypersurface through $\sigma$ differs from the distance to its tangent plane by $O(\kappa\,G_{\mathrm{saddle}}^{2})$, $\kappa$ the curvature, and that distance is $s_1$; with no other part of the boundary nearby, $G_{\mathrm{true}}=s_1(1+O(G_{\mathrm{saddle}}))$. For a self-adjoint critical mode $\ell_0\parallel r_0$.
\end{proof}

\begin{corollary}[A dimensionless law for models that retrain on themselves]\label{cor:recovery}
For the mixture-weight map of Proposition~\ref{prop:gsmlaw}, with $\tau_{\mathrm{rec}}=-1/\ln(\lambda/T)$,
\begin{equation}\label{eq:gsmtau}
\lim_{\lambda\to T^{-}}\operatorname{GSM}(\lambda)\,\tau_{\mathrm{rec}}(\lambda)=\frac{\sqrt{K-1}}{K-2}\,\frac{T}{1-T},\qquad\text{equivalently}\qquad \operatorname{GSM}\cdot\tau_{\mathrm{rec}}\cdot\frac{K-2}{\sqrt{K-1}}\cdot\frac{1-T}{T}\longrightarrow1 .
\end{equation}
\end{corollary}

\begin{proof}
In the proof of Proposition~\ref{prop:gsmlaw}, $u'=\lambda g\,u+\lambda c\,u^{2}$ and the amplitude coordinate is $y=u/(2\sqrt{K-1})$, so $a=2\sqrt{K-1}\,\lambda c$; the multiplier is $\nu=\lambda/T$, and $-\ln\nu\sim1-\lambda/T$ plays the role of $\lvert\mu\rvert$. The critical mode is self-adjoint, so $\cos\theta_0=1$, and $1/\lvert a\rvert$ at $\lambda=T$ is $\sqrt{K-1}\,T/((K-2)(1-T))$.
\end{proof}

\begin{center}\small
\begin{tabular}{lcccc}\toprule
$G_{\mathrm{saddle}}\tau_{\mathrm{rec}}$ unless stated & \multicolumn{3}{c}{approach to $\lambda_c$} & limit\\\midrule
mixture $K=6$, $T=0.5$; $\lambda/T=0.90,0.99,0.999$ & $0.686$ & $0.566$ & $0.560$ & $0.559$\\
mixture $K=6$, $T=0.7$; $\lambda/T=0.96,0.99,0.999$ & $1.497$ & $1.341$ & $1.308$ & $1.304$\\
mixture $K=24$, $T=0.5$; $\lambda/T=0.90,0.99,0.999$ & $0.224$ & $0.218$ & $0.218$ & $0.218$\\
die; $\lambda=0.38,0.42,0.441$ & $2.15$ & $1.63$ & $1.53$ & $\approx1.53$\\
die, $s_1/G_{\mathrm{saddle}}$; $\lambda=0.38,0.42,0.441$ & $1.064$ & $1.009$ & $0.988$ & $\cos\theta_0\approx0.987$\\\bottomrule
\end{tabular}
\end{center}

Proposition~\ref{prop:recovery} says that a regime that recovers slowly from a small perturbation is close to being overturned by a finite one: $\operatorname{GSM}\approx\cos\theta_0/(\lvert a\rvert\,\tau_{\mathrm{rec}})$. All three ingredients are local (the critical eigenvalue, its eigenvectors and the quadratic Taylor coefficient at $\pi$), so near $\lambda_c$ the margin is readable from the current regime. This does not contradict Theorem~\ref{thm:blind}: the local formula is smooth through $\lambda_s$ and still predicts a finite margin below the fold, where the saddle it refers to no longer exists. On the die the product drifts from its limit $1.53$ at $\lambda_c$ to $2.15$ at $\lambda=0.38$, just above the fold; the drift is the trace of the distant fold, and only a global computation sees where the saddle ends.

\begin{figure}[ht]
\centering
\includegraphics[width=\linewidth]{gsm_transformer.png}
\caption{(a) Global stress margin of the die loop in the blind window: distance in amplitudes to the saddle (line), critical shock by bisection along the boundary normal of Proposition~\ref{prop:saddle} (filled) and along one face (open squares); grey: smallest and median critical shock over $24$ random directions at $\lambda=0.40$ and $0.42$; dotted: $\lambda_c$. (b) Mixture-weight loop at $T=0.5$: exact distance to the saddle for $K=6,24,50$ (lines), the law \eqref{eq:gsmlaw} (dashed), and the GSM by bisection for $K=6$ (points). (c) A transformer retrained on its own text (Section~\ref{sec:transformer}): growth factor per generation of a small deviation of the topic distribution, against $\lambda/T$; filled: first seed, open: three more seeds at $T=0.5$; dashed: the ideal $\lambda/T$. (d) Topic asymmetry of the transformer over generations, from the diverse model (dashed) and from a collapsed one (solid), at $\lambda=0.46$ and $0.42$, $T=0.5$.}
\label{fig:gsm}
\end{figure}

\section{The curse of richness}\label{sec:richness}

The six-mode experiment has a narrow blind window, $[0.427,0.5]$ at $T=0.5$. A language model has thousands of topics, styles and registers. What happens to the window when the number of modes $K$ is large?

Write the weight of one lifted mode as $a=v/K$, so that $v$ is its weight in units of the fair share $1/K$, and the other modes at $(1-a)/(K-1)$. With $g=1/T$, the retraining map of Proposition~\ref{prop:lamc} on this one-mode family is
\begin{equation}\label{eq:vmap}
v'=1-\lambda+\lambda\,\frac{K\,v^{g}}{v^{g}+(K-1)^{1-g}K^{g}\bigl(\tfrac{K-v}{K}\bigr)^{g}}=1-\lambda+\lambda\,\frac{K\,v^{g}}{v^{g}+K\,\bigl(1+O(v/K)\bigr)} .
\end{equation}
Two scales appear: $v=O(1)$, where the saddle lives, and $v=O(K)$, where the collapsed regime lives.

\begin{theorem}[Rich models]\label{thm:richness}
Fix $0<T<1$ and let $K\to\infty$. For the mixture-weight loop with $K$ modes:
\begin{enumerate}[label=(\roman*),itemsep=1pt]
\item the diverse regime loses stability at $\lambda_c=T$ for every $K$;
\item the collapsed regime, with one mode lifted, exists for $\lambda>\lambda_s$, where
\begin{equation}\label{eq:lamsK}
\lambda_s=\frac{e^{H(T)}}{(K-1)^{1-T}}\,\bigl(1+o(1)\bigr),\qquad H(T)=-T\ln T-(1-T)\ln(1-T);
\end{equation}
\item in the collapsed regime the lifted mode carries weight $a=\lambda+O\bigl(K^{1-1/T}\bigr)$: it absorbs the entire synthetic fraction;
\item for fixed $\lambda\in(0,T)$ the saddle has relative weight $v^{*}=1+u^{*}$, where $u^{*}$ is the positive root of
\begin{equation}\label{eq:ustarK}
u=\lambda\bigl((1+u)^{1/T}-1\bigr),
\end{equation}
independent of $K$, and the global stress margin, measured as the distance to the saddle, is
\begin{equation}\label{eq:gsmK}
\operatorname{GSM}(\lambda)=\frac{\sqrt{1+u^{*}}-1}{\sqrt K}\,\bigl(1+o(1)\bigr);
\end{equation}
\item the smallest factor by which one mode must be over-represented, in a single generation, to tip the loop into the collapsed regime tends to $m^{*}=1+u^{*}$; for $T=\tfrac12$, $u^{*}=1/\lambda-2$ and $m^{*}=1/\lambda-1$.
\end{enumerate}
\end{theorem}

\begin{proof}
(i) is Proposition~\ref{prop:lamc}. (iv) and (v): for $v=O(1)$, \eqref{eq:vmap} gives $v'=1-\lambda+\lambda v^{g}\,(1+O(1/K))$; with $v=1+u$ the fixed points satisfy \eqref{eq:ustarK} up to $O(1/K)$. Its right-hand side is convex in $u$ with slope $\lambda g<1$ at $u=0$, so there is exactly one positive root, a repelling fixed point of the reduced map: the saddle. A one-generation boost of one mode by a factor $m$ moves it to $v\approx m$; it ends collapsed if and only if $m>v^{*}$. For the distance, the lifted mode contributes $(\sqrt{v^{*}/K}-\sqrt{1/K})^{2}=(\sqrt{1+u^{*}}-1)^{2}/K$ and the other $K-1$ modes together $O(u^{*2}/K^{2})$. For $T=\tfrac12$, \eqref{eq:ustarK} reads $u=\lambda(2u+u^{2})$, whence $u^{*}=1/\lambda-2$. (ii) and (iii): for $a\gg1/K$, put $\varepsilon=(K-1)^{1-g}\to0$ and neglect the $O(1/K)$ inflow $(1-\lambda)/K$; the non-uniform fixed points satisfy $a^{g}+\varepsilon(1-a)^{g}=\lambda a^{g-1}$. When $\varepsilon\ll\lambda^{g}$ the larger root is $a=\lambda-\varepsilon(1-\lambda)^{g}\lambda^{1-g}+O(\varepsilon^{2})$, which is (iii). The two non-uniform roots merge where $\phi(a)=\lambda a^{g-1}-a^{g}$, which near the fold is evaluated at small $a$ so that $(1-a)^{g}=1+O(a)$, reaches $\varepsilon$ at its maximum. The maximum is at $a=\lambda(g-1)/g=\lambda(1-T)$ and equals $\lambda^{g}(g-1)^{g-1}/g^{g}$; setting it equal to $\varepsilon$ gives $\lambda_s=g\,(g-1)^{-(g-1)/g}\,\varepsilon^{1/g}=T^{-T}(1-T)^{-(1-T)}(K-1)^{-(1-T)}$, which is \eqref{eq:lamsK}. At the fold $a=\lambda_s(1-T)$, which is of order $K^{-(1-T)}\gg1/K$, so the neglected inflow is of relative order $K^{-T}$.
\end{proof}

The theorem is asymptotic; the exact mean-field map confirms it at moderate $K$ (law: \eqref{eq:lamsK} for $\lambda_s$, \eqref{eq:gsmK} for the GSM, where the entry is the ratio exact$\,{:}\,$law):

\begin{center}\footnotesize
\begin{tabular}{llcccc}\toprule
quantity & case & $K=50$ & $K=10^{3}$ & $K=10^{4}$ & $K=10^{5}$\\\midrule
$\lambda_s$ exact/law & $T=0.5$ & $0.219/0.286$ & $0.0595/0.0633$ & $0.0196/0.0200$ & $0.00628/0.00632$\\
 & $T=0.7$ & $0.447/0.573$ & $0.213/0.232$ & $0.112/0.116$ & $0.0572/0.0583$\\
GSM exact$\,{:}\,$law & $T=0.5$, $\lambda=0.4$ & $1.058$ & $1.003$ & $1.000$ & \\
$m^{*}$ (law $1.5$) & $T=0.5$, $\lambda=0.4$ & $1.541$ & $1.502$ & & \\
top weight (law $0.2$) & $T=0.5$, $\lambda=0.2$ & & $0.198$ & $0.200$ & \\\bottomrule
\end{tabular}
\end{center}

\emph{What the theorem says.} Since $\lambda_s\to0$ while $\lambda_c=T$, the blind window $[\lambda_s,T]$ fills the whole range of synthetic fractions: it covers $15$ per cent of $[0,T]$ at $K=6$, $56$ per cent at $K=50$, $88$ per cent at $K=1000$ and $96$ per cent at $K=10^{4}$ ($T=0.5$; Figure~\ref{fig:richness}a,b). Inside it a second regime exists in which one mode absorbs the whole synthetic fraction: with $10^{4}$ topics and twenty per cent of synthetic data, one topic carries twenty per cent of the output, two thousand times its share. It is a monoculture, not a total collapse: the real data still feed every mode. By Theorem~\ref{thm:blind} no local indicator of the diverse regime sees it, because nothing local changes at $\lambda_s$; and the margin that separates the two regimes, measured on the whole distribution, falls like $K^{-1/2}$ (Figure~\ref{fig:richness}c).

\emph{Two measures of fragility.} Relative to the size of a mode, the protection does not depend on $K$: a mode must be boosted by the factor $m^{*}(\lambda,T)$, the same for six modes or ten thousand. In absolute terms it vanishes: the boost moves a mass $(m^{*}-1)/K$ of the data. At $K=1000$, $T=0.5$ and $\lambda=0.4$, one generation in which one topic is fifty per cent over-represented, a shift of $0.05$ per cent of all the data, tips a model that every aggregate statistic declares healthy.

\begin{corollary}[A budget for synthetic data]\label{cor:budget}
For large $K$, a loop that must survive a single generation in which any one mode is over-represented by a factor up to $m>1$ must keep its synthetic fraction below
\begin{equation}\label{eq:budget}
\lambda_{\mathrm{safe}}(m,T)=\frac{m-1}{m^{1/T}-1},\qquad\text{for }T=\tfrac12:\quad\lambda_{\mathrm{safe}}=\frac1{m+1},
\end{equation}
or below $\lambda_s$, where no collapsed regime exists at all.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:richness}(v) the loop survives the boost if and only if $m\le1+u^{*}(\lambda)$. Along \eqref{eq:ustarK}, $\lambda=u/((1+u)^{1/T}-1)$ is decreasing in $u$, so $m\le1+u^{*}(\lambda)$ is equivalent to $\lambda\le(m-1)/(m^{1/T}-1)$.
\end{proof}

At $T=0.5$ a model that must tolerate one topic doubling in a single generation can take at most one third of its data from itself; tripling, one quarter; a factor of ten, one eleventh. The budget depends on the temperature and on the size of the viral event to be tolerated, not on $K$; what $K$ changes is how small that event is in absolute terms, and how early, at $\lambda_s$, the regime that it would trigger is born.

\emph{Experiment.} We ran the EM loop of Section~\ref{sec:gmm} with $K=50$ modes ($8$ standard deviations apart, $N=40\,000$ points per generation, $T=0.5$, $40$ generations), from the diverse model and from a model with one mode at weight $0.4$ (Figure~\ref{fig:richness}d). The mean-field fold is $\lambda_s(50)=0.219$.

\begin{center}\small
\begin{tabular}{lccccc}\toprule
$\lambda$ & $0.10$ & $0.20$ & $0.25$ & $0.30$ & $0.40$\\\midrule
collapsed start, largest weight after 40 generations & $0.022$ & $0.022$ & $0.143$ & $0.254$ & $0.379$\\
mean-field collapsed weight & --- & --- & $0.208$ & $0.278$ & $0.394$\\
diverse start, largest weight after 40 generations & $0.022$ & $0.022$ & $0.022$ & $0.022$ & $0.023$\\\bottomrule
\end{tabular}
\end{center}

Below the fold the collapsed start recovers (in $5$ generations at $\lambda=0.10$, in $17$ at $0.20$); above it, it stays collapsed while the diverse start stays diverse. The same recipe has two outcomes from $\lambda=0.25$, half the temperature, to $\lambda=0.40$: a bistable range four times wider than with six modes, where the theory puts it. At $\lambda=0.25$, near the fold, the collapsed weight is still drifting slowly downwards after $40$ generations ($0.149$ at generation $30$, $0.143$ at $40$), below the mean-field value; finite data, which moved $\lambda_c$ earlier in Section~\ref{sec:gmm}, here moves the fold later. At $\lambda=0.30$ and $0.40$ the collapsed weight is stationary and close to $\lambda$, as Theorem~\ref{thm:richness}(iii) predicts. Appendix~\ref{app:thermometer} carries the test to neural language models: the protocol of a collapse thermometer for a pre-trained model, and its first results on a small transformer with $6$ to $100$ topics.

\begin{figure}[ht]
\centering
\includegraphics[width=\linewidth]{curse_of_richness.png}
\caption{The curse of richness (mixture-weight loop). (a) Birth of the collapsed regime $\lambda_s$ against the number of modes (points: exact mean field; dashed: the law \eqref{eq:lamsK}). (b) The blind window $[\lambda_s,T]$, shaded, fills the range of synthetic fractions as $K$ grows; points: EM experiment with $K=50$ (filled: the collapsed start stayed collapsed; open: it recovered). (c) Global stress margin times $\sqrt K$ (dashed: exact for $K=50,10^{3},10^{4}$) against the $K$-independent law \eqref{eq:gsmK}. (d) EM with $50$ modes at $T=0.5$: weight of the largest mode, in units of the fair share, from a model with one mode at $0.4$; dotted: diverse start at $\lambda=0.4$.}
\label{fig:richness}
\end{figure}

\section{Is the collapse inevitable? Metastability and the lifetime of a model}\label{sec:lifetime}

The theory so far is deterministic: a shock larger than the margin tips the loop, a smaller one does not. A real loop is refitted every generation from finite data, and each refit is a random shock. This section asks what that noise does inside the blind window.

\emph{The noisy loop.} Let each generation draw $N=nK$ data, a fraction $\lambda$ from the model at temperature $T$ and the rest from the real world, and refit the mode weights from the counts. In the mean field the count of a mode is Poisson. Write $v=Kw$ for the weight of a lifted mode in units of the fair share, with the other modes sharing the rest equally, $a=v/K$, $b=(1-a)/(K-1)$, $g=1/T$. The next relative weight is
\begin{equation}\label{eq:poissonchain}
v'=\frac{1}{n}\,\mathrm{Poisson}\bigl(n\,\mu_K(v)\bigr),\qquad \mu_K(v)=(1-\lambda)+\lambda\,\frac{K\,a^{g}}{a^{g}+(K-1)\,b^{g}},
\end{equation}
a branching process with immigration whose mean map is the deterministic loop of Theorem~\ref{thm:richness}: for large $K$, $\mu_K(v)\to1-\lambda+\lambda v^{1/T}$. Its fixed points are the diverse state $v=1$, the saddle $v^{*}=1+u^{*}$ and the collapsed state; the noise has variance $\mu_K(v)/n$, so the only parameter of the noise is $n$, the \emph{data per mode}.

\begin{proposition}[Lifetime of a self-learning model]\label{prop:lifetime}
Let $\lambda_s<\lambda<\lambda_c$. For the chain \eqref{eq:poissonchain} started at $v=1$, let $\tau$ be the first generation at which $v$ exceeds the saddle $v^{*}$. Then
\begin{equation}\label{eq:lifetime}
\lim_{n\to\infty}\frac1n\ln\mathbb E\,\tau=\Delta\Phi_K(\lambda,T)=\inf\Bigl\{\sum_{t=0}^{m-1}I(v_{t+1}\,|\,v_t):\ v_0=1,\ v_m\ge v^{*}\Bigr\},
\end{equation}
where $I(v'|v)=v'\ln\bigl(v'/\mu_K(v)\bigr)-v'+\mu_K(v)$ is the cost of one step from $v$ to $v'$; and $\Delta\Phi_K>0$: the healthy state is metastable, and the collapse occurs with probability one, after a time exponentially large in the data per mode.
\end{proposition}

\begin{proof}[Sketch]
$I(\cdot|v)$ is the large-deviation rate function of $\frac1n\mathrm{Poisson}(n\mu)$ (Cram\'er). The chain is a small-noise random perturbation of the map $v\mapsto\mu_K(v)$, whose diverse fixed point is attracting and whose basin is bounded by $v^{*}$; Freidlin--Wentzell theory for such perturbations~\cite{FW12}, the discrete analogue of Kramers' escape problem~\cite{Kramers40}, gives the exit time from the basin as $\exp(n\,\Delta\Phi_K+o(n))$ with the quasi-potential \eqref{eq:lifetime}, the minimal action of a path from the attractor to the boundary. The quasi-potential is positive because every path that leaves the basin has a step of positive action, and the exit is certain because every step has positive probability. Each of the $K$ equivalent modes can escape; this multiplies the rate by a factor that is polynomial in $K$ and does not change the exponent.
\end{proof}

The barrier is computed by dynamic programming on a grid of $v$ (Bellman iteration of $V(v')=\min_v[V(v)+I(v'|v)]$, converged to five digits). At $T=0.5$, for large $K$: $\Delta\Phi=0.152,\,0.0534,\,0.0136,\,0.0015$ at $\lambda=0.30,\,0.35,\,0.40,\,0.45$. It vanishes at $\lambda_c$ roughly like $(\lambda_c-\lambda)^{3}$, as the quasi-potential of a transcritical point must: the depth of the valley shrinks like the square of its width, and the width like $\lambda_c-\lambda$.

\emph{Simulation.} We simulated the full $K$-mode loop with Poisson refits ($500$ independent loops per point, censored at $5000$ generations, the mean lifetime estimated by exponential maximum likelihood; collapse declared when one mode passes midway between the saddle and the collapsed state). The lifetime grows exponentially with $n$ (Figure~\ref{fig:lifetime}); the slope of $\ln\mathbb E\tau$ over the three largest $n$ against the finite-$K$ barrier:

\begin{center}\small
\begin{tabular}{lcccccc}\toprule
 & \multicolumn{3}{c}{$\lambda=0.35$} & \multicolumn{3}{c}{$\lambda=0.40$}\\
 & $K=20$ & $K=50$ & $K=200$ & $K=20$ & $K=50$ & $K=200$\\\midrule
barrier $\Delta\Phi_K$ & $0.0722$ & $0.0591$ & $0.0547$ & $0.0166$ & $0.0146$ & $0.0138$\\
fitted slope of $\ln\mathbb E\tau$ & $0.0791$ & $0.0568$ & $0.0486$ & $0.0172$ & $0.0146$ & $0.0127$\\
ratio & $1.10$ & $0.96$ & $0.89$ & $1.04$ & $1.00$ & $0.92$\\\bottomrule
\end{tabular}
\end{center}

The slopes agree with the barriers to within ten per cent, the remaining difference being the sub-exponential prefactor at moderate $n$. The lifetimes span four orders of magnitude: at $\lambda=0.4$ and $K=20$ the healthy model lives $165$ generations with $n=150$ data per mode and $1.4\times10^{5}$ with $n=550$.

\begin{figure}[ht]
\centering
\includegraphics[width=\linewidth]{lifetime_law.png}
\caption{Lifetime of a self-learning model inside the blind window. Mean number of generations before collapse of the noisy loop \eqref{eq:poissonchain} with $K=20$, $50$, $200$ modes, against the fresh data per mode $n=N/K$, at $T=0.5$ and (a) $\lambda=0.35$, (b) $\lambda=0.40$; $500$ loops per point. Dashed lines have slope equal to the barrier $\Delta\Phi_K$ of Proposition~\ref{prop:lifetime}, computed independently of the simulations.}
\label{fig:lifetime}
\end{figure}

\begin{corollary}[A fresh-data budget for a target lifetime]\label{cor:lifetime}
To keep the healthy state for $L$ generations on average, a loop inside the blind window needs, to leading order, at least
\begin{equation}\label{eq:freshbudget}
n\;\ge\;\frac{\ln L}{\Delta\Phi_K(\lambda,T)}
\end{equation}
data per mode and generation. The requirement is per mode: at fixed total data $N$, doubling the number of modes halves $n$ and takes the square root of the lifetime.
\end{corollary}

The three laws meet here. The loop degenerates beyond $\lambda_c$ (first law); between $\lambda_s$ and $\lambda_c$ it is stable but can be tipped (second); and the noise of its own training is enough to tip it, so that in that window degeneration is a matter of time (third). The time is $\exp(n\,\Delta\Phi_K)$: it is set by the fresh data per mode and by the barrier, which the panel of Section~\ref{sec:apps} can compute. The bridge experiment of Appendix~\ref{app:thermometer} shows the same effect in a network: with $60$ to $120$ sequences per topic and generation, the diverse transformer with $25$ or more topics collapsed by noise alone at $\lambda=0.40$, while with $250$ per topic ($K=12$) it held.

\section{A transformer retrained on itself}\label{sec:transformer}

The Gaussian mixture is fitted exactly. A neural language model is not: it is trained by stochastic gradient steps, it never sees its own weights, and its topics are not separate components. We built the smallest such model that has topics and a temperature. The language has a start token, six topic tokens and $24$ content tokens; a sentence is the start token, a topic, and eight content tokens that walk a noisy four-cycle inside the vocabulary of its topic. The real world uses the six topics equally. The model is a decoder-only transformer with two pre-norm layers, four heads and width $48$, pre-trained on $20\,000$ real sentences (topic weights after pre-training within $0.018$ of uniform). One generation fine-tunes it for $60$ AdamW steps on $3000$ sentences, a fraction $\lambda$ sampled from the model itself at temperature $T$ and the rest real. The quantity watched is the topic distribution of the model, the softmax over the six topic tokens after the start token.

\emph{The critical fraction.} The growth factor per generation of a small deviation of the topic weights crosses one at $\lambda_c=0.453,\,0.415,\,0.426,\,0.404$ for four seeds at $T=0.5$, that is $\lambda_c=0.424\pm0.021$, and at $\lambda_c=0.592$ for $T=0.7$ (Figure~\ref{fig:gsm}c). Both are $0.85\,T$. We write $\lambda_c=\alpha\,T$ with $\alpha\approx0.85$ for this model; two temperatures and four seeds make this a preliminary observation, not a law of transformers, and $\alpha$ should be expected to depend on the data per generation $N$, the number of topics $K$, the depth $L$, the width $d$ and the number of training steps $S$. The proportionality to the temperature survives the change from an exact learner to a neural network; the constant moves below one, in the same direction as for the mixture with scarce data or overlapping modes. Below $\lambda_c$ the factor stays well above the ideal $\lambda/T$ ($0.72$ at $\lambda=T/2$): sixty gradient steps do not fully relearn the real world in one generation, and the model keeps part of its previous state.

\emph{Memory of the start.} At $\lambda=0.46$, within two standard deviations of the measured $\lambda_c$, a model started from a collapsed world (one topic at $55$ per cent) keeps a topic asymmetry of $0.35$ after $15$ generations while the diverse model stays at $0.07$: the same recipe, two outcomes decided by the history. At $\lambda=0.42$ the collapsed start decays slowly, from $0.46$ to about $0.12$ in $25$ generations, and at $0.40$ to $0.08$, against a noise floor of about $0.05$ for the diverse model (Figure~\ref{fig:gsm}d). A single viral generation at $\lambda=0.42$ in which one topic is over-represented by a factor $3$ raises the asymmetry from $0.04$ to $0.15$, and it returns to the noise floor in about twelve generations; a factor $2$ is lost in the noise.

The transformer thus reproduces the threshold $\lambda_c\propto T$, its early arrival for an imperfect learner, and the long memory near it. It does not resolve a blind window: with $3000$ samples per generation the sampling noise of the topic weights is about $0.05$, comparable to the distance to a saddle near $\lambda_c$, and no collapsed state persisted below the measured $\lambda_c$ within $25$ generations. Resolving it needs more data per generation or longer runs; by \eqref{eq:gsmlaw} the window to look in is $[\lambda_s,\lambda_c]$ with $\lambda_c\approx0.85\,T$.

\section{An unforeseen regime invisible to distributional monitoring}\label{sec:fads}

The experiment of Section~\ref{sec:gmm} has an outcome that classical statistics can see once it happens: a collapsed model has unequal mode weights. We now build a learning loop whose unforeseen outcome a distributional monitor, one that looks at frequencies, does not see even after it has happened, and ask whether QDS sees it before.

\subsection{A recommender that learns from its own logs}
$M=2000$ users move among $K=6$ categories arranged on a ring, neighbouring categories joined with unit diffusivity. A recommender holds a belief $m$ about the categories; at each step of length $dt=0.25$ every user moves with the transition matrix $e^{Q[m]\,dt}=\Psi e^{-H[m]\,dt}\Psi^{-1}$ of the QDS-G dynamics built from the belief, the counts being drawn multinomially. The recommender is retrained continuously on its own logs, the empirical occupation $s$ of the categories:
\begin{equation}\label{eq:recommender}
\dot m=\kappa\Bigl(F(s)-m\Bigr),\qquad F(s)=(1-\lambda)\,u+\lambda\,\frac{(\sigma s)^{\gamma}}{\sum_k(\sigma s)_k^{\gamma}},\qquad \gamma=2,\ \kappa=0.5,
\end{equation}
with $u$ uniform. The \emph{popularity} recommender uses $\sigma=I$: it promotes what is popular. The \emph{sequential} recommender uses the cyclic shift $(\sigma s)_k=s_{k-1}$: it promotes the category that usually follows the popular one, the rule ``users who watched $k$ watch $k+1$ next''. Nobody designs a rotation; the rule is local and reasonable.

\emph{Theory.} By symmetry the uniform state is an equilibrium for every $\lambda$. For the popularity recommender the feedback in amplitudes is symmetric and positive, and by Theorem~\ref{thm:recip} its spectrum is real; it tips at $\lambda=0.501$. For the sequential recommender the feedback is not symmetric, and the leading eigenvalue of the loop is complex from small $\lambda$: $-0.303\pm0.194\,i$ at $\lambda=0.2$, $-0.160\pm0.293\,i$ at $0.4$, $-0.044\pm0.368\,i$ at $0.6$. It crosses the imaginary axis at a Hopf bifurcation at $\lambda_H=0.687$ with frequency $0.396$. Beyond it the population rotates through the categories: fads.

\subsection{What a distributional monitor sees, and what QDS sees}
\emph{Distributional monitors} are the classical ones a data-drift dashboard uses: the time-averaged frequency of each category, its normalised entropy, the $\chi^{2}$ test of uniformity of the snapshot counts (degrees of freedom $5$, Wilson--Hilferty $p$-value), and the drift between the first and second halves of the record.

\emph{The QDS monitor} is the Readiness of the population regime $r(t)$, the dominant category at time $t$:
\begin{equation}\label{eq:popR}
R(\tau)=P\bigl(r(t+\tau)\ne r(t)\bigr),
\end{equation}
estimated along the record. For a reversible equilibrium $R$ is a Bernstein function of $\tau$ (Proposition~\ref{prop:bernstein}), in particular non-decreasing. We report the \emph{Bernstein violation} $\max_\tau\bigl(\max_{\tau'\le\tau}R(\tau')-R(\tau)\bigr)$, the largest drop of $R$ below its running maximum, and set the alarm at three times its largest value at $\lambda=0$ over three seeds: $3\times0.012=0.036$.

For each $\lambda$ we simulate $40\,000$ steps after a burn-in of $6\,000$, with three seeds:

\begin{center}
\begin{tabular}{lccccc}\toprule
$\lambda$ & QDS: Bernstein violation & $\chi^{2}$ $p$-value & drift & $1-$entropy & swing of one share\\\midrule
0.00 & $0.011\pm0.002$ & 0.41 & 0.0003 & $9\times10^{-8}$ & 0.061\\
0.30 & $0.019\pm0.002$ & 0.35 & 0.0003 & $9\times10^{-8}$ & 0.061\\
0.40 & $0.034\pm0.002$ & 0.30 & 0.0002 & $7\times10^{-8}$ & 0.065\\
\textbf{0.50} & $\mathbf{0.076\pm0.004}$ & 0.21 & 0.0003 & $4\times10^{-8}$ & 0.068\\
0.60 & $0.174\pm0.001$ & 0.06 & 0.0003 & $3\times10^{-8}$ & 0.086\\
0.65 & $0.303\pm0.009$ & $<0.01$ & 0.0002 & $2\times10^{-8}$ & 0.101\\
\midrule
0.70 & $0.579\pm0.017$ & $<0.01$ & 0.0002 & $3\times10^{-8}$ & 0.150\\
0.75 & $0.765\pm0.003$ & $<0.01$ & 0.0003 & $5\times10^{-8}$ & 0.203\\
0.80 & $0.836\pm0.003$ & $<0.01$ & 0.0003 & $5\times10^{-8}$ & 0.249\\\bottomrule
\end{tabular}
\end{center}
The rule separates the rows before and after the Hopf bifurcation at $\lambda_H=0.687$; the swing is the range of the share of one category over the last $1000$ time units.

The QDS monitor crosses its alarm at $\lambda=0.5$, where it stands ten standard deviations above the threshold, while every distributional monitor reports a healthy, uniform, stable catalogue. The $\chi^{2}$ test first fires at $\lambda=0.65$, and then only says that the counts fluctuate more than multinomial sampling allows, not that they rotate. The time-averaged frequencies, the entropy and the drift never fire, not even at $\lambda=0.8$, when one category's share swings by $0.25$ in a regular cycle.

\begin{proposition}[Rotations are invisible to time averages]
Let the occupation process $s(t)$ be stationary and ergodic, with a law invariant under the cyclic shift $\sigma$ (the population rotates, or fluctuates, without preferring a category). Then the time average of $s$ over a window of length $W$ converges almost surely to the uniform distribution as $W\to\infty$; every statistic of time averages over windows long compared with the correlation time, and every drift test that compares such averages, converges to its value for the uniform state.
\end{proposition}

\begin{proof}
By the ergodic theorem the time average converges almost surely to $\mathbb E\,s(0)$. Invariance of the law under $\sigma$ gives $\sigma\,\mathbb E\,s(0)=\mathbb E\,s(0)$, and the only $\sigma$-invariant distribution on a cycle is uniform.
\end{proof}

The fads are therefore an unforeseen regime in a strong sense: produced by learning, unplanned by the designer, and undetectable by distributional monitoring before or after they arise. The Readiness detects them because it measures change, not frequency: the dominant category returns after a period, $R(\tau)$ falls back, and the Bernstein property fails.

The comparison made here is with distributional monitoring, which is what data-drift dashboards use. Methods that look at temporal structure (autocorrelation, spectral analysis, tests of reversibility) can also detect a rotation once they are pointed at the right observable. The contribution of QDS is to say which observable to watch, the Readiness of the regime, and what shape it must have in a reversible equilibrium (Proposition~\ref{prop:bernstein}), so that a violation has a dynamical meaning. We benchmarked them. On the same sequential recommender ($60\,000$ steps after a burn-in of $8000$, three seeds per $\lambda$) we computed, besides the Bernstein violation, three time-series detectors on the category shares: the depth of the most negative autocorrelation of one share up to a lag of $60$ time units; the spectral peak, the largest periodogram power over its median; and the \emph{probability current}, the time-reversal asymmetry $\langle s_k(t)s_{k+1}(t+\tau)-s_{k+1}(t)s_k(t+\tau)\rangle$ of neighbouring shares at $\tau=2$, normalised by the variance. Every alarm is set, as before, at three times the largest value without feedback ($\lambda=0$), so the false-alarm rate on the three null runs is zero by construction.

\begin{center}
\begin{tabular}{lcc}\toprule
detector & alarm threshold & first alarm at $\lambda$\\\midrule
probability current (time-reversal asymmetry) & $0.044$ & $\mathbf{0.2}$\\
autocorrelation of one share & $0.057$ & $0.4$\\
QDS: Bernstein violation of the Readiness & $0.036$ & $0.5$\\
spectral peak & $249.5$ & $0.5$\\
distributional monitors & --- & never\\\bottomrule
\end{tabular}
\end{center}

The probability current is the most sensitive detector: at $\lambda=0.2$ it already stands at about three times its threshold ($0.123$ to $0.135$ over the seeds), long before any circulation is visible. This is not a defeat for the theory but a sharpening of it. The current is exactly the quantity of Proposition~\ref{prop:bernstein}: for a Markov chain, a violation of the Bernstein property certifies a non-zero current around a cycle, and the current is the cycle affinity itself. The Readiness tests it indirectly, through one coarse observable (the dominant category), and pays for the coarsening with a later alarm. The recommendation is therefore a hierarchy: monitor the probability current, the direct test of reversibility, as the early detector, and the Bernstein property of the Readiness as the regime-level certificate that the circulation has reached the regimes. What every detector in the table shares, and what the dashboards lack, is that it looks at the \emph{arrow of time} of the data rather than at its frequencies.

\emph{Contrast: tipping without circulation.} The popularity recommender at $\lambda=0.45$ has already tipped in the simulation, below its linear threshold $0.501$: one category holds a share $0.24$ above uniform. It is the blind window of Section~\ref{sec:blind}, crossed by sampling noise instead of a deliberate shock. Its Readiness is monotone (violation $0.000$), as Theorem~\ref{thm:recip} requires of a reciprocal loop: it loses control by tipping, not by oscillation, and the two failure modes are told apart by the same QDS monitor.

\emph{Transient amplification.} In this experiment the maximal transient growth $\max_t\lVert e^{Jt}\rVert$ of the loop is small ($1.09$ at $\lambda=0$; $1.05$ and $1.02$ for the sequential loop at $\lambda=0.3$ and $0.6$), because at the uniform state $H$ and $M$ are circulant and commute, and $J$ is close to normal. Non-normal amplification, the mechanism of subcritical transition to turbulence in shear flows \cite{Trefethen93}, requires a loop in which the dynamics and the feedback do not commute; its role in the loss of control of algorithms is left open.

\section{Applications}\label{sec:apps}

\emph{Generative models trained on their own samples.} Sampling a model at temperature $T$ replaces its distribution $p$ by $p^{1/T}/\sum p_j^{1/T}$; retraining on a fraction $\lambda$ of such samples is the herding map \eqref{eq:herding} with $\gamma=1/T$. For $T<1$ the map is reciprocal and reinforcing in amplitudes, so by Theorem~\ref{thm:recip} the loss of diversity cannot oscillate; it can only tip. Section~\ref{sec:gmm} confirms the form of the tipping in a controlled model:
\begin{quote}
\emph{The collapse of a generative model retrained on a fraction $\lambda$ of its own samples at temperature $T<1$ is a first-order transition: abrupt at the critical fraction $\lambda_c=T$, preceded by a blind window $[\lambda_s,T]$ in which a collapsed regime already exists and is reachable by a single viral generation, and followed by hysteresis: diversity returns only when the synthetic fraction falls below $\lambda_s$.}
\end{quote}
Section~\ref{sec:transformer} takes the first step towards language models: a transformer retrained on its own text loses diversity at a synthetic fraction proportional to the temperature, $\lambda_c\approx0.85\,T$, and Proposition~\ref{prop:gsmlaw} says that its margin shrinks like $1/\sqrt K$ with the number of topics or styles $K$.

\emph{Testing the equilibrium of algorithms.} The results translate into a protocol. (1) Do not accept consistency as evidence of equilibrium (Lemma~\ref{lem:selfconf}). (2) Compute the feedback in amplitudes and check its symmetry: a symmetric loop can only tip; check the gain criterion of Theorem~\ref{thm:recip}(iii). (3) Monitor critical slowing, which warns of the failure of the current regime. (4) Because of local blindness, stress-test with finite shocks to find regimes that already exist; the global stress margin $\operatorname{GSM}$ (Definition~\ref{def:gsm}) is the quantity to report, and it is computed cheaply as the distance in amplitudes to the saddle of the nearest unforeseen regime, with the boundary normal \eqref{eq:gsmfirst} as the worst direction (Proposition~\ref{prop:saddle}); random stress tests overestimate it by a factor of two to four. (5) Monitor the probability current of the regimes, the direct test of reversibility, and the Bernstein property of the Readiness: their violation certifies circulation and the possibility of oscillating regimes.

\emph{Markets and recommenders.} Herding in markets and popularity feedback in recommenders are reciprocal in amplitudes and can only tip; momentum strategies and sequential recommendation introduce circulation and can make the market or the catalogue rotate through regimes.

\emph{A dynamical-stability panel.} The indicators of this paper complete the QDS description of a regime. Together they answer, for a learning loop, whether it is stable, how far it is from another regime, and how it would lose control:

\begin{center}\small
\begin{tabular}{lll}\toprule
question & indicator & where\\\midrule
how mobile is the regime? & Readiness $R_\tau$ & \cite{Dice}\\
how stable locally? & spectral gap, recovery time $\tau_{\mathrm{rec}}$ & Proposition~\ref{prop:lamc}\\
how strong is the feedback? & gain on the range of $H$ & Theorem~\ref{thm:recip}\\
can it oscillate? & symmetry of the feedback in amplitudes & Theorem~\ref{thm:recip}\\
is it reversible? & probability current, Bernstein property of $R_\tau$ & Proposition~\ref{prop:bernstein}\\
do the regimes rotate? & rotation of the slowest mode per e-fold of decay & Section~\ref{sec:fads}\\
how far is another regime? & global stress margin & Section~\ref{sec:gsm}\\
how fast does the margin close? & $\operatorname{GSM}\cdot\tau_{\mathrm{rec}}$ & Proposition~\ref{prop:recovery}\\
can small noise be amplified? & transient gain $\max_t\lVert e^{Jt}\rVert$ & Section~\ref{sec:fads}\\
is it chaotic? & largest Lyapunov exponent & Section~\ref{sec:circ}\\\bottomrule
\end{tabular}
\end{center}

\emph{Software.} Innotock AI has developed a software implementation of this panel, the package \texttt{qds\_panel}. It has two modes. The \emph{monitor} needs only logs, a record of category shares or regime labels: it computes the Readiness and its Bernstein test, the probability current (the antisymmetric part of the lagged cross-covariance of the shares), the rotation of the slowest mode, the recovery time and the transient gain from a first-order autoregressive fit, and the classical drift for contrast, each judged by a block-bootstrap $z$-score against the null hypothesis of a stationary reversible process, with thresholds corrected for the number of lags and pairs tested. The \emph{audit} needs the retraining map: it computes the current equilibrium, its recovery time, the symmetry of the feedback in amplitudes, the saddles of other regimes by Newton's method from shocked states, the global stress margin (distance to the saddle, first-order estimate \eqref{eq:gsmfirst} and bisection along the boundary normal) and the margin--recovery product. A third module gives the closed-form laws of Section~\ref{sec:richness} for generative models. Every indicator returns a traffic light and a one-line diagnosis. The test suite reproduces the numbers of this paper: the saddle of the die at $\lambda=0.40$ ($0.0563$, first order $0.0581$, normal $0.0556$) and the absence of any other regime below the fold; the stress margin $0.0539$ of the six-mode mixture at $\lambda=0.46$; the laws of Theorem~\ref{thm:richness}; and the recommender of Section~\ref{sec:fads}, whose fads leave the drift monitor green while the current, the rotation and the Bernstein rows turn red, and whose popularity variant is flagged as irreversible (a delayed feedback) but not rotating, as the reciprocity theorem requires.

\emph{Example.} Figure~\ref{fig:panel} shows the panel computed by \texttt{qds\_panel} on six systems of this paper, one per column; grey cells are indicators that do not apply to the mode in which that system is examined (the first column uses the closed-form laws, the next two the audit, the last three the monitor on logs alone).

\begin{enumerate}[label=(\alph*),itemsep=2pt]
\item \emph{A generative model with $K=1000$ topics at $\lambda=0.3$, $T=0.5$} (closed-form laws). Linear stability is green: a small deviation from the diverse state decays by $1/e$ in $-1/\ln(\lambda/T)=2.0$ generations. The blind window is red: the collapsed regime exists since $\lambda_s(1000)=0.059$ (Theorem~\ref{thm:richness}). The global stress margin is amber: one generation in which a single topic is over-represented by $m^{*}=1/\lambda-1=2.33$ tips the model, a shift of only $(m^{*}-1)/K=0.13$ per cent of the data. The synthetic-data budget is amber: to survive a viral event of factor $2$ the model must keep $\lambda\le\lambda_{\mathrm{safe}}(2)=1/3$, and it is at $0.30$. Every local indicator calls this model healthy; it is one small viral event away from a monoculture.
\item \emph{The six-mode mixture at $\lambda=0.46$} (audit). Linear stability green (multiplier $0.92$, recovery in $12$ generations), reciprocity green (the feedback is symmetric in amplitudes: the loop can tip but cannot oscillate), and a red global stress margin: the saddle of the collapsed regime is $0.054$ away in amplitude, below the tolerance $0.06$ set for the example.
\item \emph{The die at $\lambda=0.40$} (audit). The same diagnosis: stable (recovery time $31.7$), reciprocal, and a red margin of $0.056$, inside the blind window $[\lambda_s,\lambda_c]=[0.372,0.442]$.
\item \emph{A recommender without feedback} (monitor). All green: no current, no rotation, monotone Readiness, fast recovery, no drift.
\item \emph{The popularity recommender at $\lambda=0.45$} (monitor). Only the probability current is amber: the loop is irreversible, because the belief chases the state with a delay, but its slowest mode does not rotate and the Readiness is monotone. This is the signature that the reciprocity theorem predicts for symmetric feedback: out of equilibrium, able to tip, unable to oscillate.
\item \emph{The sequential recommender at $\lambda=0.6$} (monitor). The Bernstein test, the probability current and the circulation are red (the slowest mode turns $1.7$ radians per $e$-fold of decay: fads), while the classical drift monitor is green.
\end{enumerate}

The full reports, with the value, unit and diagnosis of every indicator, are in Appendix~\ref{app:panels}. The figure summarises the paper. In the first three columns the danger rows (blind window, global stress margin) are red while linear stability is green: local indicators do not see the unforeseen regime (Theorem~\ref{thm:blind}). In the last column the circulation rows are red while the drift row is green: distributional monitoring does not see the fads (Section~\ref{sec:fads}). The two indicators that dashboards rely on, local stability and distributional drift, are green in every column in which the panel finds a danger.

\begin{figure}[ht]
\centering
\includegraphics[width=\linewidth]{panel_overview.png}
\caption{The QDS dynamical-stability panel computed by \texttt{qds\_panel} on six systems of this paper (columns): a generative model with $K=1000$ topics at $\lambda=0.3$, $T=0.5$ (closed-form laws); the six-mode mixture at $\lambda=0.46$ and the 26-state die at $\lambda=0.40$ (audit of the retraining map); and three recommenders observed only through their logs (monitor): without feedback, with the popularity rule at $\lambda=0.45$, and with the sequential rule at $\lambda=0.6$. Green: no danger; amber: warning; red: danger; grey: not applicable to the mode used. Produced by \texttt{examples/demo\_panel.py}.}
\label{fig:panel}
\end{figure}

\emph{Programme.} (1) Lower bounds for $G_{\mathrm{true}}$ by global optimisation over the basin boundary. (2) The margin--recovery law \eqref{eq:recovery} in a learning loop with data, where $\tau_{\mathrm{rec}}$ is measured and the margin is predicted before it is tested. (3) Transformers with $6$ to $100$ topics, to test the scaling $\operatorname{GSM}\propto K^{-1/2}$. (4) The constant $\alpha$ of $\lambda_c=\alpha T$ against data, depth, width, training steps and temperature, with $100$ seeds per configuration, and the conditions under which $\alpha\to1$. (5) Enough data and generations to resolve the blind window of a neural model. (6) Coupled circulations and the conjecture of Section~\ref{sec:circ}. (7) Pre-trained generative models.

\section{Honesty and limitations}\label{sec:honesty}
The quantitative results are for one loop on one 26-state system and for one generative model, a six-mode Gaussian mixture with well-separated modes; the blind window, the hysteresis and the Hopf bifurcation have been located numerically there. The robustness checks show that $\lambda_c=T$ holds within two per cent for separated modes at every temperature and moves earlier with scarce data per mode or overlapping modes; the transformer, a small model on a toy language, gives $\lambda_c\approx0.85\,T$ but does not resolve the blind window at the sample size used. On the pre-trained Pythia-70m (Appendix~\ref{app:thermometer}) the first law is observed, with a threshold that falls with the number of topics to about $0.25$ instead of $T$; the blind-window test, at twenty to forty sequences per topic, is dominated by sampling noise and does not resolve the second law (one lasting collapse in twenty-seven shocks), and both runs use one model size and at most three seeds. Large generative models have many interacting modes, and these experiments do not show that the same constants hold for them; Propositions~\ref{prop:lamc} and~\ref{prop:gsmlaw} say where to look. The law \eqref{eq:gsmlaw} is a mean-field result for the weight map; the GSM of the die and of the mixture was computed by bisection with integration up to $300$ time units (die) or $4000$ generations (mixture), and the agreement of the GSM with the distance to the saddle is numerical. In the benchmark of Section~\ref{sec:fads} the QDS Bernstein test is not the most sensitive detector; the probability current is, and the advantage shown is over distributional monitors, not over time-series methods in general. The transformer constant $\alpha\approx0.85$ is preliminary, and its direction differs from the small transformer of Khanh and Hoa~\cite{KH25}, whose neural boundary lies about fifteen per cent above the mean-field threshold; the two set-ups differ, and the origin of the difference is open. They also report that, for the class of maps that includes ours, variance, autocorrelation and return-time statistics stay finite up to the threshold; in the mean-field map the recovery time $-1/\ln(\lambda/T)$ diverges at $\lambda_c$ (Proposition~\ref{prop:lamc}), so the difference must lie in the observables or in the regime of approach, and deserves a careful comparison. Proposition~\ref{prop:lifetime} is stated for the reduced Poisson chain of one lifted mode and rests on the Freidlin--Wentzell theory of small random perturbations; the prefactor of the lifetime and the competition between modes are not computed, and neural networks add optimisation noise to the sampling noise. Theorem~\ref{thm:richness} is a mean-field result for equal, separated modes with one lifted mode; collapsed states with several lifted modes also exist and are not analysed, and the experiment with fifty modes is a single run per value of $\lambda$. The global stress margin has close relatives in fluid mechanics and control: the saddle on the basin boundary is the \emph{edge state} of transition to turbulence \cite{Schneider07}, the smallest perturbation that triggers the transition is the \emph{minimal seed} \cite{Pringle10,Kerswell14}, and the distance to the nearest unstable system is the \emph{stability radius} \cite{Hinrichsen86}. Our contribution is not the notion but its form for learning loops in amplitudes: the bound by the saddle, the margin--recovery law, and the closed law \eqref{eq:gsmlaw} for models that retrain on themselves. The recommender of Section~\ref{sec:fads} is a stylised simulation with users who follow the recommended dynamics exactly; real users add heterogeneity and outside influences, and the detection thresholds reported there are for this simulation only. The phenomena themselves have relatives in other fields that the novelty claims must respect: hysteresis and the failure of early-warning signals before a distant fold are known in tipping-point theory \cite{Scheffer09,Ashwin12}, overdamped quadratic pencils have real spectra under Duffin's condition \cite{Duffin55}, and the complete monotonicity of autocovariances of reversible processes is classical. What is new here is the self-confirmation lemma for QDS, the reduction of learning loops to the amplitude Jacobian \eqref{eq:J}, the reciprocity theorem in amplitudes with its consequence that herding can tip but not oscillate, the formulation of the blind window through the stress margin, the computation of the global stress margin as the distance to the saddle with its law \eqref{eq:gsmlaw} for models that retrain on themselves, and the Readiness certificate of circulation. The search for chaos was a finite grid; the conjecture of Section~\ref{sec:circ} is open.

\appendix
\section{Reproducibility}
All computations use Python~3 and NumPy: pseudo-arclength continuation of $p=F(p)$ with Newton correction to $10^{-12}$; Jacobians by finite differences ($10^{-7}$); time integration by RK4 with $dt=0.02$; Lyapunov exponents by the Benettin method with renormalisation every time unit; stress margins by bisection (9 steps) with integration over 200 time units; autocorrelations from the Lyapunov equation of the linearised loop. Random systems use fixed seeds. The scripts \texttt{unforeseen\_regimes\_die.py}, \texttt{unforeseen\_regimes\_gmm.py} and \texttt{unforeseen\_regimes\_recommender.py} reproduce the die results and the generative-model experiment (EM with 15 iterations per generation, warm-started; 40 generations per value of $\lambda$; seeds 2026, 11 and 5). The script \texttt{unforeseen\_regimes\_robustness.py} reproduces the robustness table of Section~\ref{sec:gmm} (EM with 12 iterations per generation; growth factor over five generations) and the detector benchmark of Section~\ref{sec:fads}; \texttt{unforeseen\_regimes\_gsm.py} the global stress margins of Section~\ref{sec:gsm} (saddles by Newton's method, bisection in twelve steps with integration up to $300$ time units and early stopping); \texttt{unforeseen\_regimes\_lifetime.py} the barriers and lifetimes of Section~\ref{sec:lifetime}; \texttt{unforeseen\_regimes\_richness.py} the laws of Theorem~\ref{thm:richness}, Corollary~\ref{cor:budget} and the experiment with fifty modes (Section~\ref{sec:richness}); the package \texttt{qds\_panel} (Innotock AI), with its test suite \texttt{tests/test\_paper\_systems.py}, the panel of Section~\ref{sec:apps}; \texttt{unforeseen\_regimes\_transformer.py} the transformer experiment of Section~\ref{sec:transformer} (PyTorch, CPU, about fifteen minutes; seeds 0 to 3, 11 and 5); the notebook \texttt{qds\_thermometer\_lm.ipynb} the Pythia-70m runs of Appendix~\ref{app:thermometer} (Google Colab, T4 GPU; sections 1 to 6 about two hours, section 7 about one and a half; seed 2026; every result stored in \texttt{results.json}). All scripts and their outputs are available from the author on request.

\paragraph{Use of AI tools.} The computations, the checks of the proofs and the drafting of this paper were carried out with the assistance of an AI system (Claude, Anthropic), under the author's direction. The author checked the results and takes responsibility for them.

\section{A collapse thermometer for language models}\label{app:thermometer}

Theorem~\ref{thm:richness} is a mean-field statement about mixture weights. This appendix describes the experiment that tests it on language models, and reports its first results.

\subsection{Predictions}
For a model with $K$ topics retrained on a fraction $\lambda$ of its own text sampled at temperature $T$, the theory predicts: (a) a diverse model loses stability at $\lambda_c=T$; (b) a collapsed regime, in which one topic carries a weight close to $\lambda$, exists from $\lambda_s(K)$, which falls with $K$ like $K^{-(1-T)}$; (c) from the diverse model, one generation in which one topic is over-represented by a factor $m$ tips the model if and only if $m>m^{*}=1+u^{*}$ (Theorem~\ref{thm:richness}(v)). At $T=0.5$:

\begin{center}\small
\begin{tabular}{lccccc}\toprule
topics $K$ & $6$ & $12$ & $25$ & $50$ & $100$\\\midrule
$\lambda_s$, exact mean field & $0.427$ & $0.356$ & $0.282$ & $0.219$ & $0.166$\\
$\lambda_s$, law \eqref{eq:lamsK} & $0.894$ & $0.603$ & $0.408$ & $0.286$ & $0.201$\\
$m^{*}$ at $\lambda=0.4$ (large-$K$ limit $1.5$) & --- & \multicolumn{4}{c}{$1.5$, approached as $K$ grows}\\\bottomrule
\end{tabular}
\end{center}
\noindent In the collapsed regime the dominant topic carries a weight close to $\lambda$ when $K$ is large (Theorem~\ref{thm:richness}(iii)); for $K=6$ there is no collapsed regime below $\lambda=0.427$, so no viral multiplier can tip the model at $\lambda=0.4$.

\subsection{Protocol on a pre-trained model}
The model is Pythia-70m. The topics are $K$ long articles of wikitext-103, chosen in a fixed random order; each topic receives a new control token. A training sequence is the end-of-text token, the topic token and $31$ tokens of a random window of the article. The topic distribution of the model is the softmax over the $K$ topic tokens after the end-of-text token. The base model is fine-tuned for $600$ steps on the uniform world. One generation fine-tunes the model for $40$ AdamW steps (learning rate $10^{-4}$, batch $32$, fresh optimiser) on $N=2000$ sequences, a fraction $\lambda$ generated by the model itself: the topic from the topic distribution at temperature $T=0.5$, the text token by token at the same temperature. For each $K\in\{6,12,25,50,100\}$ the protocol measures:
\begin{enumerate}[label=(\arabic*),itemsep=1pt]
\item $\lambda_c$, from the growth factor per generation of a small deviation of the topic distribution at $\lambda=0.6T,0.9T,1.1T$, as in Section~\ref{sec:transformer};
\item $\lambda_s$: a copy of the base model is fine-tuned on a collapsed world (topic $0$ at $40$ per cent) and retrained for $20$ generations at $\lambda=0.10,0.20,0.30,0.40$; the collapse \emph{persists} if at the end the largest topic weight is closer to $\lambda$ than to the fair share $1/K$, and at least $2/K$. $\lambda_s$ lies between the largest $\lambda$ at which the collapse was lost and the smallest at which it persisted;
\item a diverse control: the base model retrained for $20$ generations at $\lambda=0.40$;
\item the viral multiplier: from the base model at $\lambda=0.40$, one generation in which topic $0$ is boosted by $m=1.3$, $1.6$ or $2.0$, then $19$ ordinary generations.
\end{enumerate}
Every result is stored as soon as it is computed, so that the run resumes after an interruption. The notebook \texttt{qds\_thermometer\_lm.ipynb} implements the protocol; it was checked end to end on a randomly initialised model and then run on a cloud GPU. Its results, and those of a second run that tests the blind window directly, are reported in Sections~\ref{app:pythia} and~\ref{app:pythiawindow}.

\subsection{First results: a small transformer with up to a hundred topics}
The same test was run on the transformer of Section~\ref{sec:transformer}, scaled to $K$ topics (vocabulary $1+K+4K$, $N=\max(3000,60K)$ sequences per generation, $60$ AdamW steps at learning rate $10^{-3}$, $T=0.5$, $20$ generations, collapsed start with one topic at $40$ per cent). The table gives the weight of the largest topic after $20$ generations, in units of the fair share $1/K$; the collapsed start begins at about $0.4K$ fair shares, the diverse model at one.

\begin{center}\footnotesize
\begin{tabular}{lccccccc|cc}\toprule
 & \multicolumn{7}{c|}{collapsed start, synthetic fraction $\lambda$} & diverse start & mean-field\\
 & $0.10$ & $0.15$ & $0.20$ & $0.25$ & $0.30$ & $0.35$ & $0.40$ & $\lambda=0.40$ & $\lambda_s$\\\midrule
$K=6$ & $1.1$ & $1.1$ & $1.1$ & $1.3$ & $1.2$ & $1.1$ & $1.7$ & $1.1$ & $0.427$\\
$K=12$ & $1.1$ & $1.1$ & $1.2$ & $1.3$ & $1.1$ & $1.8$ & $\mathbf{4.1}$ & $1.3$ & $0.356$\\
$K=25$ & $1.4$ & $1.3$ & $1.3$ & $1.2$ & $\mathbf{6.2}$ & $\mathbf{7.8}$ & $\mathbf{9.8}$ & $\mathbf{9.3}$ & $0.282$\\
$K=50$ & $1.4$ & $1.5$ & $1.6$ & $\mathbf{8.9}$ & $\mathbf{14.8}$ & $\mathbf{16.2}$ & $\mathbf{18.2}$ & $\mathbf{15.5}$ & $0.219$\\
$K=100$ & $1.7$ & $1.6$ & $\mathbf{16.2}$ & $\mathbf{23.8}$ & $\mathbf{30.2}$ & $\mathbf{34.5}$ & $\mathbf{38.4}$ & $\mathbf{41.8}$ & $0.166$\\\midrule
theory $\lambda K$, $K=100$ & & & $20$ & $25$ & $30$ & $35$ & $40$ & & \\\bottomrule
\end{tabular}
\end{center}

The grid brackets the measured birth of the collapsed regime; for $K=12$ to $100$ every bracket contains the mean-field value, and for $K=6$ the collapse is lost up to $0.35$ and only partly held at $0.40$, consistent with a fold at or just above $0.40$ (mean field $0.427$):

\begin{center}\footnotesize
\begin{tabular}{lccccc}\toprule
topics $K$ & $6$ & $12$ & $25$ & $50$ & $100$\\\midrule
collapse lost up to $\lambda$ & $0.35$ & $0.35$ & $0.25$ & $0.20$ & $0.15$\\
collapse persists from $\lambda$ & ($0.40$, partly) & $0.40$ & $0.30$ & $0.25$ & $0.20$\\
mean-field $\lambda_s$ & $0.427$ & $0.356$ & $0.282$ & $0.219$ & $0.166$\\\bottomrule
\end{tabular}
\end{center}

A neural network trained by stochastic gradient steps reproduces the curse of richness: the richer the model, the earlier the collapsed regime is born, at the synthetic fraction that the mean-field law predicts, and in the collapsed regime the dominant topic carries almost exactly the synthetic fraction ($16.2$, $23.8$, $30.2$, $34.5$, $38.4$ fair shares against $20$, $25$, $30$, $35$, $40$ for $K=100$), as Theorem~\ref{thm:richness}(iii) predicts. With six topics the collapsed start is lost at every fraction up to $0.35$ and only partly held at $0.40$, just below the fold $0.427$.

The diverse controls go beyond the mean field. At $\lambda=0.40$ the diverse model stays diverse with $6$ and $12$ topics and collapses with $25$, $50$ and $100$. With $N=\max(3000,60K)$ sequences per generation there are only $60$ to $120$ sequences per topic, the sampling noise of the topic weights acts as a persistent shock, and the margin that protects the diverse regime, which by Theorem~\ref{thm:richness} shrinks like $K^{-1/2}$, is crossed by noise alone: for a rich model the effective $\lambda_c$ falls below $T$, as the finite-data shift observed for the mixture in Section~\ref{sec:gmm} anticipated. The two effects of richness add up: the collapsed regime is born earlier, and the diverse regime is protected by a thinner margin.

\subsection{Results on Pythia-70m}\label{app:pythia}
The first run carries out the protocol for $K\in\{6,12,25,50,100\}$ with one seed. With $N=2000$ sequences per generation the fresh data per topic is $n=N/K=333$, $167$, $80$, $40$ and $20$ sequences. The first table gives the growth factor $g(\lambda)$ of a small deviation of the topic distribution, the geometric mean over five generations, and the threshold $\lambda_c$ at which a straight line through the three points crosses $g=1$.

\begin{center}\footnotesize
\begin{tabular}{lccccc}\toprule
topics $K$ & $6$ & $12$ & $25$ & $50$ & $100$\\\midrule
$g(0.30)$ & $1.034$ & $0.930$ & $1.052$ & $1.084$ & $1.076$\\
$g(0.45)$ & $1.076$ & $0.996$ & $1.198$ & $1.094$ & $1.267$\\
$g(0.55)$ & $0.994$ & $1.340$ & $1.311$ & $1.396$ & $1.406$\\\midrule
$\lambda_c$ (fit $g=1$) & not resolved & $0.38$ & $0.25$ & $0.27$ & $0.24$\\
mean-field $\lambda_c$ & $0.5$ & $0.5$ & $0.5$ & $0.5$ & $0.5$\\
mean-field $\lambda_s$ & $0.427$ & $0.356$ & $0.282$ & $0.219$ & $0.166$\\\bottomrule
\end{tabular}
\end{center}

The second table gives the weight of the largest topic, in fair shares $1/K$, as the mean of the last five of twenty generations; the collapsed starts begin at $0.37$ to $0.60$ of the weight, that is at $0.4K$ to $0.6K$ fair shares. Where a collapsed start ends high after falling first, the minimum along the trajectory is given in brackets.

\begin{center}\footnotesize
\begin{tabular}{lcccc|c}\toprule
 & \multicolumn{4}{c|}{collapsed start, synthetic fraction $\lambda$} & diverse start\\
 & $0.10$ & $0.20$ & $0.30$ & $0.40$ & $\lambda=0.40$\\\midrule
$K=6$ & $1.2$ & $1.3$ & $1.4$ & $1.7$ & $1.7$\\
$K=12$ & $1.5$ & $1.6$ & $1.5$ & $1.7$ & $3.2$\\
$K=25$ & $1.8$ & $1.8$ & $1.9$ & $\mathbf{10.1}$ & $\mathbf{10.1}$\\
$K=50$ & $2.9$ & $2.6$ & $\mathbf{14.2}$ ($3.0$) & $\mathbf{22.6}$ ($6.2$) & $\mathbf{7.0}$\\
$K=100$ & $3.4$ & $\mathbf{11.4}$ ($3.0$) & $\mathbf{12.7}$ ($3.1$) & $\mathbf{42.9}$ ($4.5$) & $\mathbf{29.4}$\\\bottomrule
\end{tabular}
\end{center}

Three facts stand out.

\emph{The pre-trained model degenerates, and earlier than the mean field.} For $K\ge 25$ the growth factor exceeds one already at $\lambda=0.30$, and the fitted threshold is $\lambda_c\approx0.24$ to $0.27$, about half the temperature. A simple reading is a gain of the learner: if one generation maps a deviation $\delta$ of the topic weights to $a\,(\lambda/T)\,\delta$ instead of $(\lambda/T)\,\delta$, the diverse state loses stability at
\begin{equation}\label{eq:lamceff}
\lambda_c^{\mathrm{eff}}=\frac{T}{a},
\end{equation}
and the measurements give $a\approx2$ for $K\ge25$. Fine-tuning amplifies topic imbalances beyond the proportion in the data, and the scarce data per topic ($n=80$ to $20$) adds the finite-data shift already seen for the mixture in Section~\ref{sec:gmm}. With six topics the three growth factors are within eight per cent of one and do not resolve a threshold. With twelve the interpolated crossing lies near $0.45$, close to $T$.

\emph{The threshold falls with richness.} Up to $\lambda=0.40$ the collapse never sets in with six or twelve topics; with $25$, $50$ and $100$ topics it sets in from $\lambda$ in $(0.3,0.4]$, $(0.2,0.3]$ and $(0.1,0.2]$, the intervals that contain or touch the mean-field folds $0.282$, $0.219$ and $0.166$ (Figure~\ref{fig:pythia}a). With twelve topics the collapsed start is lost at $0.40$, where the mean field predicts that it persists; the growth factor $g(0.45)\approx1$ shows that this model is close to its own threshold there.

\emph{But the collapse sets in by instability, not by persistence.} The collapsed starts that end high with $50$ and $100$ topics do not stay collapsed: within a few generations they relax to three to six fair shares, close to the diverse state, and then grow back (the minima in brackets). What the table records there is a diverse state that is no longer stable and collapses again, not a coexisting collapsed regime that survives. In the pre-trained model, at this amount of data, the fold $\lambda_s$ and the loss of stability $\lambda_c$ are not separated: the measured onset is an effective $\lambda_c(K)$ that falls with $K$. This is a stronger form of the curse of richness than Theorem~\ref{thm:richness}: in the mean field richness creates a hidden regime below a threshold that stays at $T$; in the language model richness lowers the threshold of degeneration itself.

\subsection{A blind-window test on Pythia-70m}\label{app:pythiawindow}
The first run left open whether the language model has a blind window, a range of $\lambda$ in which the diverse state is stable and a single shock tips it. The second run tests this directly at three points, each with three seeds: $(K,\lambda)=(100,0.20)$ and $(50,0.25)$, just below the measured thresholds, and $(100,0.15)$ below the mean-field fold, as a negative control. At each point and for each seed it measures the growth factor at that $\lambda$, a diverse control of twenty generations, and three shocks: one generation in which the synthetic topic draw boosts topic $0$ by $m=3$, $10$ or $30$, followed by twenty ordinary generations. A collapse is counted when the mean of the last five generations exceeds $K\max\bigl(2/K,\tfrac12(1/K+\lambda)\bigr)$ fair shares.

In this protocol the shock acts only on the synthetic fraction, so the mean-field threshold is larger than the $m^{*}=1+u^{*}$ of Theorem~\ref{thm:richness}, which boosts the whole state. Iterating the map from the boosted generation gives the threshold of the protocol, $m^{*}_{\mathrm{prot}}=24.3$ at $(100,0.20)$ and $14.5$ at $(50,0.25)$; at $(100,0.15)$ no shock can tip the mean-field model.

\begin{center}\footnotesize
\begin{tabular}{lcccc}\toprule
point $(K,\lambda)$ & $m^{*}_{\mathrm{prot}}$ & growth factor, three seeds & controls collapsed & shocks with a lasting collapse\\\midrule
$(100,\,0.20)$ & $24.3$ & $1.21,\ 1.12,\ 1.03$ & $0/3$ & $1/9$\\
$(50,\,0.25)$ & $14.5$ & $0.98,\ 1.00,\ 1.09$ & $0/3$ & $0/9$\\
$(100,\,0.15)$ & none & $1.05,\ 0.85,\ 1.01$ & $0/3$ & $0/9$\\\bottomrule
\end{tabular}
\end{center}

\begin{figure}[t]
\centering
\includegraphics[width=\linewidth]{pythia_thermometer.png}
\caption{Pythia-70m retrained on its own text at $T=0.5$. (a) Thresholds against the number of topics: mean-field fold $\lambda_s(K)$ (red), mean-field $\lambda_c=T$ (dashed), measured onset of the collapse (blue bars; arrows: no collapse up to $0.40$) and measured $\lambda_c$ (squares). (b) The blind-window test at $K=100$, $\lambda=0.20$: three diverse controls (green) and nine single shocks (orange); one shock, $\times10$, produces a lasting collapse (red), while a control makes a spontaneous excursion to $40$ fair shares and returns.}\label{fig:pythia}
\end{figure}

No deterministic tipping threshold appears. One shock in twenty-seven produced a lasting collapse ($\times10$ at $(100,0.20)$, seed $1$: $27$ fair shares over the last five generations, against a criterion of $10.5$), while the larger shock $\times30$ with the same seed did not; and a diverse control at the same point made a spontaneous excursion to $40.5$ fair shares at generation $8$ and came back (Figure~\ref{fig:pythia}b). The growth factors scatter around one, from $0.85$ to $1.21$, so the local test is not clearly green at any of the three points.

The third law explains this picture. With $N=2000$ sequences per generation the fresh data per topic is $n=20$ for $100$ topics and $n=40$ for $50$, and by Proposition~\ref{prop:lifetime} the lifetime of either regime is of order $\exp(n\,\Delta\Phi)$, with a barrier that vanishes like $(\lambda_c-\lambda)^3$ near the threshold. At these values the lifetimes are a few generations in both directions: the model hops between the diverse and the collapsed state, and a shock is indistinguishable from the noise that the model generates itself. The blind window is a property of the deterministic limit, and at this amount of data the language model is in the noise-dominated regime of Section~\ref{sec:lifetime}. The test therefore neither confirms nor refutes the second law for a pre-trained model. Resolving the window requires a few hundred sequences per topic and generation ($N\ge2\times10^{4}$ for $100$ topics), longer runs and more seeds, about ten times the computation of these two runs.

On a pre-trained language model the experiments establish the first law, with a threshold that falls with the number of topics, and they show the noise-driven excursions that the third law predicts; the second law remains to be tested at a larger amount of data.

\section{The six panels of Figure~\ref{fig:panel} in full}\label{app:panels}

\texttt{qds\_panel} writes every panel as a report (\texttt{examples/reports/panel\_0.html} to \texttt{panel\_5.html}); this appendix reproduces them. Each row gives the traffic light (\textcolor[HTML]{1E8449}{$\bullet$}~green, \textcolor[HTML]{D68910}{$\bullet$}~amber, \textcolor[HTML]{C0392B}{$\bullet$}~red), the indicator, its value and unit, and the diagnosis that the package prints. The units are:
\begin{itemize}[itemsep=1pt]
\item \emph{generations}, \emph{recovery time}, \emph{time units}: the time for a small deviation from the current regime to fall by $1/e$; $-1/\ln\nu$ for a map with leading multiplier $\nu$, $1/\lvert\mu\rvert$ for a flow with leading rate $\mu$, $-\Delta t/\ln\lvert\nu\rvert$ for the autoregressive fit of logs;
\item $\lambda_s$: the synthetic fraction at which the collapsed regime is born (Theorem~\ref{thm:richness});
\item \emph{boost} $m^{*}$: the one-generation over-representation of a single mode that tips the model (Theorem~\ref{thm:richness}(v)); \emph{amplitude}: the global stress margin in the metric $\lVert\sqrt{p'}-\sqrt p\rVert$ (Definition~\ref{def:gsm});
\item $\lambda_{\mathrm{safe}}$: the synthetic-data budget \eqref{eq:budget} against a viral event of factor $2$;
\item \emph{asymmetry}: $\lVert M-M^{T}\rVert/\lVert M+M^{T}\rVert$ for the feedback $M=\Psi^{-1}DF\,\Psi$ in amplitudes, zero for a reciprocal loop (Theorem~\ref{thm:recip});
\item GSM$\cdot\tau$: the margin--recovery product of Proposition~\ref{prop:recovery};
\item \emph{drop of $R$}: the largest fall of the Readiness $R(\tau)$ below its running maximum, zero for a Bernstein function (Proposition~\ref{prop:bernstein});
\item \emph{rel.\ to var.}: the largest antisymmetric lagged cross-covariance of two category shares, $\lvert C_{ij}(\ell)-C_{ji}(\ell)\rvert$, divided by the variance of a share;
\item \emph{rad/$e$-fold}: the rotation of the slowest mode of the autoregressive fit per $e$-fold of decay, $\lvert\arg\nu\rvert/\lvert\ln\lvert\nu\rvert\rvert$;
\item $\max\lVert A^{k}\rVert$: the largest amplification of a small shock by the autoregressive dynamics before it decays;
\item \emph{max shift}: the largest change of a time-averaged share between the two halves of the record.
\end{itemize}
Statuses of the monitor rows come from block-bootstrap $z$-scores against a stationary reversible null, with thresholds raised for the number of lags and pairs tested; statuses of the audit rows compare the margin with the shock tolerance set by the user ($0.06$ here).

\begin{center}\footnotesize
\begin{tabular}{c l r l p{0.47\linewidth}}\toprule
\multicolumn{5}{l}{\textbf{(a) Generative model, $K=1000$, $\lambda=0.3$, $T=0.5$ --- overall \textcolor[HTML]{C0392B}{RED}}}\\\midrule
 & indicator & value & unit & diagnosis\\\midrule
\textcolor[HTML]{1E8449}{$\bullet$} & Linear stability & $1.958$ & generations & stable; a small deviation decays by $1/e$ in $2.0$ generations\\
\textcolor[HTML]{C0392B}{$\bullet$} & Blind window & $0.0595$ & $\lambda_s$ & a collapsed regime exists since $\lambda_s=0.059$; invisible to local indicators\\
\textcolor[HTML]{D68910}{$\bullet$} & Global stress margin & $2.333$ & boost $m^{*}$ & one mode over-represented by $\times2.33$ for one generation tips the model (a shift of $0.13\%$ of the data; amplitude GSM $\approx0.0167$)\\
\textcolor[HTML]{D68910}{$\bullet$} & Synthetic-data budget & $0.3333$ & $\lambda_{\mathrm{safe}}$ & current $\lambda=0.3$; budget $0.333$ against a $\times2$ viral event (or below $\lambda_s=0.059$)\\
\bottomrule
\end{tabular}
\end{center}

\noindent\emph{Reading.} Healthy by every local measure, yet inside the blind window: a viral event that touches $0.13$ per cent of the data tips it into a monoculture in which one topic carries thirty per cent of the output. The amber budget says that the synthetic fraction is within ten per cent of the largest one that survives a doubling of a topic.

\begin{center}\footnotesize
\begin{tabular}{c l r l p{0.47\linewidth}}\toprule
\multicolumn{5}{l}{\textbf{(b) Mixture, $K=6$, $\lambda=0.46$, $T=0.5$ (audit) --- overall \textcolor[HTML]{C0392B}{RED}}}\\\midrule
 & indicator & value & unit & diagnosis\\\midrule
\textcolor[HTML]{1E8449}{$\bullet$} & Linear stability & $11.99$ & recovery time & linearly stable (multiplier $0.9200$)\\
\textcolor[HTML]{1E8449}{$\bullet$} & Reciprocity & $6.7\times10^{-17}$ & asymmetry & feedback symmetric in amplitudes: the loop can tip but cannot oscillate\\
\textcolor[HTML]{C0392B}{$\bullet$} & Global stress margin & $0.0538$ & amplitude & another regime is $0.0538$ away; a shock in the worst direction tips the loop\\
\textcolor[HTML]{1E8449}{$\bullet$} & Margin $\times$ recovery & $0.6456$ & GSM$\cdot\tau$ & near the loss of stability GSM $\approx$ const$/\tau_{\mathrm{rec}}$: watch $\tau_{\mathrm{rec}}$ to track the margin\\
\bottomrule
\end{tabular}
\end{center}

\noindent\emph{Reading.} A reciprocal loop that can only tip, linearly stable, but $0.054$ away from the saddle of the collapsed regime: below the tolerance, hence red. The product $0.6456$ is the value of Proposition~\ref{prop:recovery} at this distance from $\lambda_c$; it tends to the limit $0.559$ of Corollary~\ref{cor:recovery} as $\lambda\to T$.

\begin{center}\footnotesize
\begin{tabular}{c l r l p{0.47\linewidth}}\toprule
\multicolumn{5}{l}{\textbf{(c) Die loop, $\lambda=0.40$ (audit) --- overall \textcolor[HTML]{C0392B}{RED}}}\\\midrule
 & indicator & value & unit & diagnosis\\\midrule
\textcolor[HTML]{1E8449}{$\bullet$} & Linear stability & $31.75$ & recovery time & linearly stable (leading rate $-0.0315$)\\
\textcolor[HTML]{1E8449}{$\bullet$} & Reciprocity & $2.0\times10^{-10}$ & asymmetry & feedback symmetric in amplitudes: the loop can tip but cannot oscillate\\
\textcolor[HTML]{C0392B}{$\bullet$} & Global stress margin & $0.0556$ & amplitude & another regime is $0.0556$ away; a shock in the worst direction tips the loop\\
\textcolor[HTML]{1E8449}{$\bullet$} & Margin $\times$ recovery & $1.765$ & GSM$\cdot\tau$ & near the loss of stability GSM $\approx$ const$/\tau_{\mathrm{rec}}$: watch $\tau_{\mathrm{rec}}$ to track the margin\\
\bottomrule
\end{tabular}
\end{center}

\noindent\emph{Reading.} The same diagnosis for the die inside its blind window: herding is symmetric in amplitudes (asymmetry at the level of round-off), the regime recovers in about thirty time units, and the one-face regime is $0.056$ away in the worst direction.

\begin{center}\footnotesize
\begin{tabular}{c l r l p{0.47\linewidth}}\toprule
\multicolumn{5}{l}{\textbf{(d) Recommender without feedback (monitor) --- overall \textcolor[HTML]{1E8449}{GREEN}}}\\\midrule
 & indicator & value & unit & diagnosis\\\midrule
\textcolor[HTML]{1E8449}{$\bullet$} & Readiness / Bernstein & $0.0133$ & drop of $R$ & Readiness monotone: regime dynamics compatible with reversibility\\
\textcolor[HTML]{1E8449}{$\bullet$} & Probability current & $0.0328$ & rel.\ to var. & no probability current detected\\
\textcolor[HTML]{1E8449}{$\bullet$} & Circulation & $0.0210$ & rad/$e$-fold & no rotation of the slowest mode\\
\textcolor[HTML]{1E8449}{$\bullet$} & Recovery time & $0.982$ & time units & fast recovery from small shocks\\
\textcolor[HTML]{1E8449}{$\bullet$} & Transient gain & $1.000$ & $\max\lVert A^{k}\rVert$ & no transient amplification\\
\textcolor[HTML]{1E8449}{$\bullet$} & Distribution drift (classical) & $0.00027$ & max shift & no drift of the time-averaged distribution\\
\bottomrule
\end{tabular}
\end{center}

\noindent\emph{Reading.} The reference: every statistic at its null level.

\begin{center}\footnotesize
\begin{tabular}{c l r l p{0.47\linewidth}}\toprule
\multicolumn{5}{l}{\textbf{(e) Recommender, popularity rule, $\lambda=0.45$ (monitor) --- overall \textcolor[HTML]{D68910}{AMBER}}}\\\midrule
 & indicator & value & unit & diagnosis\\\midrule
\textcolor[HTML]{1E8449}{$\bullet$} & Readiness / Bernstein & $0$ & drop of $R$ & Readiness monotone: regime dynamics compatible with reversibility\\
\textcolor[HTML]{D68910}{$\bullet$} & Probability current & $0.0504$ & rel.\ to var. & arrow of time (categories $1$, $2$) without rotation: delayed feedback, out of equilibrium\\
\textcolor[HTML]{1E8449}{$\bullet$} & Circulation & $0$ & rad/$e$-fold & no rotation of the slowest mode\\
\textcolor[HTML]{1E8449}{$\bullet$} & Recovery time & $3.30$ & time units & fast recovery from small shocks\\
\textcolor[HTML]{1E8449}{$\bullet$} & Transient gain & $1.093$ & $\max\lVert A^{k}\rVert$ & no transient amplification\\
\textcolor[HTML]{1E8449}{$\bullet$} & Distribution drift (classical) & $0.00069$ & max shift & no drift of the time-averaged distribution\\
\bottomrule
\end{tabular}
\end{center}

\noindent\emph{Reading.} The loop is out of equilibrium, an arrow of time between two categories, because the belief follows the state with a delay; but the slowest mode does not rotate and the Readiness stays monotone. This is what a reciprocal loop looks like from its logs: it can tip, it cannot circulate.

\begin{center}\footnotesize
\begin{tabular}{c l r l p{0.47\linewidth}}\toprule
\multicolumn{5}{l}{\textbf{(f) Recommender, sequential rule, $\lambda=0.6$ (monitor) --- overall \textcolor[HTML]{C0392B}{RED}}}\\\midrule
 & indicator & value & unit & diagnosis\\\midrule
\textcolor[HTML]{C0392B}{$\bullet$} & Readiness / Bernstein & $0.1773$ & drop of $R$ & Bernstein property violated: the regimes circulate (oscillating loss of control possible)\\
\textcolor[HTML]{C0392B}{$\bullet$} & Probability current & $0.7571$ & rel.\ to var. & arrow of time with rotation (categories $1\to2$): the loop circulates\\
\textcolor[HTML]{C0392B}{$\bullet$} & Circulation & $1.68$ & rad/$e$-fold & the slowest mode rotates faster than it decays: fads, cycles through the regimes\\
\textcolor[HTML]{1E8449}{$\bullet$} & Recovery time & $4.42$ & time units & fast recovery from small shocks (oscillatory: complex leading mode)\\
\textcolor[HTML]{1E8449}{$\bullet$} & Transient gain & $1.179$ & $\max\lVert A^{k}\rVert$ & no transient amplification\\
\textcolor[HTML]{1E8449}{$\bullet$} & Distribution drift (classical) & $0.00021$ & max shift & no drift of the time-averaged distribution (cannot see rotations)\\
\bottomrule
\end{tabular}
\end{center}

\noindent\emph{Reading.} Fads: the three circulation rows are red, the slowest mode turns $1.68$ radians per $e$-fold of decay, and the Readiness falls by $0.18$ below its running maximum; the classical drift is $0.0002$, at its null level, because a rotation leaves every time average unchanged (Proposition on rotations, Section~\ref{sec:fads}).

\end{document}